\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{graphicx,array,booktabs}
\usepackage{enumitem}
\usepackage[linesnumbered,ruled,vlined]{algorithm2e}
\usepackage{aliascnt}
\usepackage{xcolor}
\definecolor{dunkelblau}{rgb}{0,0,0.65}
\definecolor{dunkelgruen}{rgb}{0,0.4,0}
\usepackage[colorlinks,linkcolor=dunkelblau,citecolor=dunkelgruen,
urlcolor=dunkelblau,linktocpage=true,
pdfauthor={On-Hei Solomon Lo and Kenta Ozeki},
pdftitle={Four-connected triangulations are four-ordered hamiltonian}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\graphicspath{{figures/}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{claim}{theorem}

\aliascntresetthe{claim}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{lemma}{lemma}{lemmas}\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}\Crefname{corollary}{Corollary}{Corollaries}
\crefname{claim}{claim}{claims}\Crefname{claim}{Claim}{Claims}
\crefname{definition}{definition}{definitions}\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}\Crefname{remark}{Remark}{Remarks}

\newcommand{\BG}{\operatorname{BG}}
\newcommand{\BT}{\mathcal T}
\newcommand{\seq}[1]{\langle #1\rangle}
\newcommand{\cat}{\mathbin\Vert}

\SetKwInput{KwInput}{Input}
\SetKwInput{KwOutput}{Output}
\SetKwFunction{Sweep}{Sweep}
\SetKw{Return}{return}

\begin{document}
\title[4-ordered hamiltonian triangulations]{Four-connected triangulations are four-ordered hamiltonian}
\author[O.-H.S. Lo]{On-Hei Solomon Lo}
\address{School of Mathematical Sciences, Key Laboratory of Intelligent Computing and Applications (Tongji University), Ministry of Education, Tongji University, Shanghai 200092, People's Republic of China}
\email{ohsolomon.lo@gmail.com}
\author[K. Ozeki]{Kenta Ozeki}
\address{Faculty of Environment and Information Sciences, Yokohama National University, Yokohama 240-8501, Japan}
\email{ozeki-kenta-xr@ynu.ac.jp}
\date{}

\begin{abstract}
A graph with at least four vertices is $4$-ordered hamiltonian if,
for any four distinct vertices $a,b,c,d$, it has a Hamilton cycle
containing $a,b,c,d$ in this cyclic order. We prove that every
$4$-connected planar triangulation is
$4$-ordered hamiltonian, resolving a question of Goddard.
Our main tool is the following nested path-pair theorem.
If a near-triangulation has no separating triangle and has outer cycle
$abcda$, then its interior vertices admit an ordering $v_1,\ldots,v_t$
such that, for every $0\le i\le t$, the induced subgraphs on
$\{a,b,v_1,\ldots,v_i\}$ and $\{c,d,v_{i+1},\ldots,v_t\}$ have
Hamilton paths with ends $a,b$ and $c,d$, respectively.
\end{abstract}

\maketitle
\sloppy

\section{Introduction}\label{sec:statement}

Throughout this paper graphs are finite and simple, and
triangulations are planar; a fixed embedding may be regarded as an
embedding in the plane or in the sphere. A
\emph{Hamilton cycle} is a cycle containing every vertex of the graph,
and a graph with such a cycle is \emph{hamiltonian}. 

In 1931, Whitney~\cite{Whitney1931} proved that every $4$-connected
planar triangulation has a Hamilton cycle. In 1956, Tutte~\cite{Tutte1956} proved that every
$4$-connected planar graph is hamiltonian, removing the triangulation hypothesis.

One direction of subsequent research asks how much additional
structure can be prescribed in a spanning path or cycle.
Thomassen~\cite{Thomassen1983} proved that every $4$-connected planar
graph is \emph{hamiltonian-connected}, meaning that any two distinct
vertices are the ends of a Hamilton path. Sanders~\cite{Sanders1997}
strengthened this by allowing the path to contain any prescribed
edge other than the edge joining its ends. Thomas and
Yu~\cite{ThomasYu1994} extended Tutte's theorem to $4$-connected projective-planar graphs. Tutte paths and cycles, whose bridges have few attachments, provide a common method in
these results. Connectivity turns control of the attachments into
a spanning conclusion.

A further requirement is to prescribe the order in which vertices
are encountered. For an integer $k$ with $3\le k\le |V(G)|$, a graph
$G$ is \emph{$k$-ordered} if, for every ordered set
$(v_1,\ldots,v_k)$ of distinct vertices, there is a cycle meeting
$v_1,\ldots,v_k$ in that cyclic order. If such a cycle can always be
chosen to be Hamilton, then $G$ is \emph{$k$-ordered hamiltonian}.
The case $k=4$ is the first nontrivial order requirement for a
Hamilton cycle. Up to reversing and rotating a cycle, four fixed
vertices have three possible cyclic orders, and all three must be
realized.

For general graphs, connectivity alone can force ordered cycles.
McCarty, Wang, and Yu~\cite{McCartyWangYu2020} proved that every
$7$-connected graph is $4$-ordered, and that $7$ is the exact
connectivity threshold for this conclusion. Their result concerns
cycles without a spanning requirement. In the planar setting,
Goddard~\cite{Goddard2002} proved that every $4$-connected triangulation is $4$-ordered.

To unify Whitney's and Goddard's theorems, Goddard (see~\cite{GoddardQuestion}) asked whether every $4$-connected triangulation is
$4$-ordered hamiltonian. Ozeki~\cite{Ozeki2015}
also formulated this conjecture and proved it for $5$-connected triangulations. Passing from $5$-connectivity to $4$-connectivity permits
separating quadrangles and degree-$4$ vertices. A construction must
then preserve both the spanning property and the allocation of the
specified vertices across these local configurations. Our main result
settles the $4$-connected case.

\begin{theorem}\label{thm:ordered}
Every $4$-connected triangulation is $4$-ordered hamiltonian.
\end{theorem}

The principal tool is a theorem about two paths in a disk. A
\emph{near-triangulation} is a $2$-connected plane graph whose bounded
faces are triangles. A triangle is \emph{separating} if it has vertices
strictly on both sides. The following theorem gives a single ordering
that simultaneously controls all the partitions of the interior
vertices into a prefix and a complementary suffix.

\begin{theorem}\label{thm:main}
Let $G$ be a near-triangulation without separating triangles, with
outer cycle $Q=u_1u_2u_3u_4u_1$. Put
$I=V(G)\setminus\{u_1,u_2,u_3,u_4\}$ and $t=|I|$.
There is an ordering $v_1,\ldots,v_t$ of $I$ such that, for every
$0\le i\le t$, there are vertex-disjoint paths $P_1^{(i)},P_2^{(i)}$
with ends $u_1,u_2$ and $u_3,u_4$, respectively, satisfying
\[
\begin{aligned}
V(P_1^{(i)})&=\{u_1,u_2\}\cup\{v_1,\ldots,v_i\},\\
V(P_2^{(i)})&=\{u_3,u_4\}\cup\{v_{i+1},\ldots,v_t\}.
\end{aligned}
\]
\end{theorem}

We call these \emph{nested path pairs}. The nesting concerns the
vertex sets of the paths; their edge sets need not be nested.
At an endpoint index the path with no interior vertex is the
corresponding outer edge. In particular, a disk with $t$ interior
vertices has at least $t+1$ different spanning path pairs with the
specified pairing. The theorem also allows a cut to be chosen
immediately after any specified vertex in the ordering. This
simultaneous control of the two sides is useful both for prescribing
vertex orders and for distinguishing spanning structures.

We prove a stronger constructive statement. After adding a degree-$2$
vertex behind each of the two endpoint edges, we produce a sequence
of induced near-triangulations whose boundary trees are subcubic.
A recursive sweep maintains a left comb on the growing side,
with support conditions that allow recursive prefixes to be lifted
to the original graph. Dillencourt's
criterion~\cite{Dillencourt1990} then supplies the Hamilton paths.
The ordering and one pair of paths for every index can be constructed
in $O(|V(G)|^2)$ time.

To prove \Cref{thm:ordered}, we use the geometry of this construction
as well as the conclusion of \Cref{thm:main}. In a minimum
counterexample, deleting the closed neighbourhood of one specified
vertex leaves the other three specified vertices in one closed
boundary cell. We protect this cell while processing a source fan.
The two resulting combs can have small branches whose attachments
must be changed to obtain paths using only edges of the original
triangulation. These branches are unmarked degree-$4$ vertices.
Their possible attachments form a forest, which permits the required
reassignment. Applying the construction at two thresholds in the
ordering of the remaining three specified vertices yields all three
cyclic orders.

The reduction to a common boundary cell uses the quadrilateral
endpoint-path result of Liu and Yu~\cite{LiuYu2021} and adapts the
pentagonal separator arguments of Liu, Wang, and Yu~\cite{LiuWangYu2026}
to obtain a single spanning path. We make this dependence explicit
in the local lemmas. The nested construction, the protection of the
marked cell, and the recovery of paths in the original graph supply
the additional control needed for the ordered Hamilton cycle.

The nested theorem also has a short counting application. A
quantitative form of Whitney's theorem asks for a lower bound on
the number of Hamilton cycles. The recent work of Liu, Wang, and
Yu~\cite{LiuWangYu2026} gives the sharp bound
$2(n-2)(n-4)$ for an $n$-vertex $4$-connected planar triangulation,
resolving the Hakimi--Schmeichel--Thomassen conjecture. We give a
short derivation of a quadratic bound from \Cref{thm:main}, together
with classical theorems of Mader~\cite{Mader1972} and
Sanders~\cite{Sanders1997}.

\begin{corollary}\label{cor:quadratic}
Every $4$-connected triangulation on $n$ vertices has at least
$n^2/392$ Hamilton cycles.
\end{corollary}

The proof uses an edge-minimal $4$-connected spanning subgraph when
the degree-$4$ vertices are independent. Otherwise, it contracts
an edge joining two degree-$4$ vertices, and the nested path pairs
provide a linear number of additional Hamilton cycles at that step.

The paper is organized as follows. In
\Cref{sec:prelim,sec:algorithm,sec:elementary,sec:protected,sec:lifting,sec:macro,sec:correctness}
we develop the nested construction and prove \Cref{thm:main}.
After collecting the required Tutte-path results in
\Cref{sec:classical}, we establish the marked-separator reductions in
\Cref{red:section,pent:section,cell:section}. The guarded fan,
attachment forest, and recovery of original paths are treated in
\Cref{app:fansection,app:toothsection,app:forestsection,app:pathsection}.
We complete the proof of \Cref{thm:ordered} in \Cref{app:assembly}
and give the counting application in \Cref{sec:quadratic}.

\section{Preliminaries}\label{sec:prelim}

Paths and cycles are simple. For an oriented path $P$ and vertices $x,y$ occurring in this order, $P[x,y]$ is their subpath; parentheses exclude the indicated ends. A \emph{disk} of a plane graph includes its boundary. The filled disk bounded by a cycle consists of all vertices, edges, and faces on or inside that cycle.

\subsection{Boundary graphs and boundary trees}

For a near-triangulation $K$ with outer cycle $O_K$, define
\[
 \BG(K)=K[V(O_K)].
\]
A \emph{boundary chord} is an edge of $\BG(K)$ not on $O_K$. A boundary vertex incident with a boundary chord is a \emph{chord-end}; other boundary vertices are \emph{free}. The \emph{boundary tree} $\BT(K)$ is the weak dual of $\BG(K)$. Its vertices are the bounded faces of $\BG(K)$, and its edges correspond to boundary chords. We identify a tree vertex with its boundary-graph face when discussing incidence. In particular, this tree records the decomposition by outer chords, not the decomposition into blocks.

\begin{definition}\label{def:nice}
A near-triangulation $K$ is \emph{boundary-subcubic} if it has no separating triangle and $\Delta(\BT(K))\le3$.
\end{definition}

The degree bound concerns the boundary tree, not vertex degrees in $K$.

\subsection{Rooted combs}

A leaf of a tree has degree at most $1$. A vertex of degree $3$ in a subcubic tree is a \emph{branching vertex}. Let $T$ be a plane tree rooted at a leaf $\rho$. If $T$ is nontrivial, let $\tau$ be the first leaf other than $\rho$ encountered in the anticlockwise facial traversal starting at $\rho$; otherwise put $\tau=\rho$. The segment of this traversal up to its first visit to $\tau$ is the path $T[\rho,\tau]$, since any excursion off that path would visit another leaf before returning. We call $T[\rho,\tau]$ the \emph{first spine}. For a boundary tree rooted at an ear, we use the traversal beginning on the $a_0$-side of the ear, with the orientation in \eqref{eq:outer} below.

\begin{definition}\label{def:comb}
A rooted plane tree $(T,\rho)$ is a \emph{left comb} if it is subcubic and every branching vertex lies on $T[\rho,\tau]$. The $1$-vertex rooted tree is also a left comb.

An \emph{active mark} of a left comb is a vertex $\lambda$ on $T[\rho,\tau]$ such that $\deg_T(\lambda)\le2$ and every branching vertex lies on $T[\rho,\lambda]$. We require $\lambda\ne\rho$ unless $T$ has one vertex. Relative to this mark, $T[\rho,\lambda]$ is the \emph{active spine}. Each component off the active spine, together with its attachment vertex, is a path, called a \emph{tooth}. When $\deg_T(\lambda)=2$, the continuation beyond $\lambda$ is included among the teeth.
\end{definition}

Thus all teeth lie to the right of the active spine. Branching vertices are allowed on the spine; the first contour segment to the mark contains no other leaf. We say that a boundary tree is \emph{left-combed} when, with its specified root, it is a left comb. Active marks will be used only in the proof, not in the algorithm.

\begin{figure}[!ht]
\centering
\includegraphics[width=.70\textwidth]{figures/comb.pdf}
\caption{A left comb. The full first spine is the path from $\rho$ to $\tau$; its initial subpath from $\rho$ to the active mark $\lambda$ is drawn thick. Every branching vertex lies on the active spine. The two paths to the right and the continuation from $\lambda$ to $\tau$ are the teeth relative to $\lambda$.}
\label{fig:comb}
\end{figure}

\subsection{2-ear instances}

A \emph{$2$-ear instance} is a near-triangulation $F$ without separating triangles whose outer cycle, in clockwise order, is
\begin{equation}\label{eq:outer}
 a_0\,\alpha\,a_1\,b_1\,\beta\,b_0\,a_0,
 \qquad a_0a_1,b_0b_1\in E(F).
\end{equation}
Write
\[
 A_*:=\{a_0,\alpha,a_1\},\qquad B_*:=\{b_0,\beta,b_1\},
 \qquad M:=V(F)\setminus(A_*\cup B_*).
\]
Put $m:=|M|$. The vertices of $M$ are \emph{movable}. The source and target root faces are the triangles $a_0\alpha a_1$ and $b_0\beta b_1$, denoted by $\rho_A$ and $\rho_B$. The vertices $\alpha,\beta$ have degree $2$; this follows from the absence of separating triangles.

To obtain this formulation from $G$, add degree-$2$ vertices $w_1,w_2$ behind $u_1u_2,u_3u_4$, respectively. Then
\[
 (a_0,\alpha,a_1,b_1,\beta,b_0)=(u_1,w_1,u_2,u_3,w_2,u_4).
\]
We will prove the following stronger ordering statement.

\begin{theorem}\label{thm:strong}
For every $2$-ear instance $F$, the algorithm in \Cref{sec:algorithm} returns an ordering $v_1,\ldots,v_m$ of $M$ such that, for all $0\le i\le m$, the graphs
\[
 F[A_*\cup\{v_1,\ldots,v_i\}]
 \quad\text{and}\quad
 F[B_*\cup\{v_{i+1},\ldots,v_m\}]
\]
are boundary-subcubic. Moreover, the boundary tree of the first graph, rooted at $\rho_A$, is left-combed.
\end{theorem}

\section{The leftmost-pin algorithm}\label{sec:algorithm}

We first give the algorithm. Its well-definedness is established in \Cref{prop:macro}, and correctness at every individual transfer is proved in \Cref{sec:correctness}.

\subsection{A round and its two frontiers}

At the beginning of a nonterminal round, we have a set $A$ with
\[
 A_*\subseteq A\subsetneq V(F)\setminus B_*,\quad
 B:=V(F)\setminus A,\quad K_A:=F[A],\quad K_B:=F[B].
\]
The maintained properties are that both sides are near-triangulations, the upper boundary tree is a left comb, and the lower boundary tree is a path from $\rho_B$ to its other end $\mu$. We call $\mu$ the \emph{terminal cell}. Its boundary in $\BG(K_B)$ is a cycle. The filled disk represented by $\mu$ is the \emph{terminal disk}; its unique chordal side is its \emph{gate}. A nonterminal lower graph has more than one boundary-tree vertex, since $b_0b_1$ is a chord whenever $K_B$ is larger than its fixed ear.

Orient the frontiers
\[
 P_A:=O_{K_A}-\alpha\quad\text{from $a_0$ to $a_1$},\qquad
 P_B:=O_{K_B}-\beta\quad\text{from $b_0$ to $b_1$}.
\]
A vertex $q\in B$ \emph{supports} an edge $xy$ of $P_A$ if $qxy$ is the facial triangle on its $B$-side. Such a vertex is unique. We choose the pin $p$ according to
\begin{equation}\label{eq:leftmost}
 p=\min_{P_B}\bigl\{q\in V(\partial\mu)\setminus B_*:
 q\text{ is free in }K_B\text{ and supports an edge of }P_A\bigr\}.
\end{equation}
The order on $P_B$ is from $b_0$ to $b_1$. Fixed target vertices are excluded; in a nonterminal state they cannot be eligible anyway. Supporting an upper edge is equivalent to having at least two upper neighbors, by \Cref{lem:strip}. A \emph{round state} is the resulting pair $(A,p)$. The proof will establish that this rule always has a candidate.

Let
\begin{equation}\label{eq:cw}
 c:=\text{the first neighbor of $p$ on $P_A$},\qquad
 w:=\text{the last neighbor of $p$ on $P_A$}.
\end{equation}
Thus $c\ne w$. The symbol $w$ here is a local attachment vertex, not a new ear.

\subsection{The left and right pieces}\label{subsec:pieces}

Let $O^-$ be the outer cycle of $K_B-p$. A \emph{new chord} is a boundary chord of $K_B-p$ that was not a boundary chord of $K_B$.

Among new chords $ab$ with $a\in V(P_B[b_0,p))$, choose the one for which the $a$--$b$ arc of $O^-$ containing $\beta$ is shortest. Denote it by $a_Lb_L$. The \emph{left piece} $L$ consists of the vertices of the closed disk bounded by
\[
 P_B[a_L,p]\cup pb_L\cup b_La_L
\]
other than $a_L,b_L,p$. If there is no such chord, set $L=\varnothing$ and let $a_L=b_L$ be the neighbor of $p$ on $P_B[b_0,p]$.

Define $a_Rb_R$ and the \emph{right piece} $R$ symmetrically, with $a_R\in V(P_B(p,b_1])$. For a nonempty right piece the defining cycle is
\[
 P_B[p,a_R]\cup a_Rb_R\cup b_Rp.
\]
If the right chord does not exist, set $R=\varnothing$ and let $a_R=b_R$ be the neighbor of $p$ toward $b_1$.

There need not be only two new chords. Rather, the new chords form at most two \emph{nested families}, one on each side of the pin. Each extreme choice is unique and encloses all the smaller pockets on its side. We call $L$ and $R$ the two \emph{pockets}; each comprises all vertices of its extreme disk except the three specified boundary vertices.

\subsection{Recursive calls}\label{subsec:calls}

\paragraph{Right call.}
When $R\ne\varnothing$, form the graph induced by
\[
 \{p,w,a_R,b_R\}\cup R
\]
and add every missing edge $wz$ for $z\in V(P_B[p,a_R])$. These edges are drawn as a fan along the indicated path. The resulting disk has outer cycle $pwa_Rb_Rp$. Add a new ear $\alpha_R$ behind $pw$ and a new ear $\beta_R$ behind $a_Rb_R$. The right recursive instance $F_R$ has labels
\begin{equation}\label{eq:rightlabels}
 (a_0,\alpha,a_1,b_1,\beta,b_0)
   =(p,\alpha_R,w,a_R,\beta_R,b_R).
\end{equation}
Its movable set is exactly $R$. The extra fan edges are auxiliary. Only the returned \emph{vertex order}, not these edges, is used in the parent instance.

\paragraph{Left call.}
When $L\ne\varnothing$, the induced graph on
\[
 \{c,p,b_L,a_L\}\cup L
\]
has outer cycle $cpb_La_Lc$. Add an ear $\alpha_L$ behind $cp$ and an ear $\beta_L$ behind $a_Lb_L$. The left recursive instance $F_L$ has labels
\begin{equation}\label{eq:leftlabels}
 (a_0,\alpha,a_1,b_1,\beta,b_0)
   =(c,\alpha_L,p,b_L,\beta_L,a_L).
\end{equation}
Its movable set is $L$. No artificial fan edges are needed on this side.

\subsection{Updating the round state}

After outputting the pin, the complete right order, and the complete left order, set
\begin{equation}\label{eq:update}
 A^+:=A\cup\{p\}\cup R\cup L,\qquad B^+:=V(F)\setminus A^+.
\end{equation}
If $B^+=B_*$, stop. Otherwise begin the next round, selecting its pin anew by \eqref{eq:leftmost}. The update uses neither the active mark nor the tooth supporters.

\begin{algorithm}[htbp]
\caption{\textsc{Sweep} (the leftmost-pin sweep)}\label{alg:sweep}
\KwInput{A $2$-ear instance $F$ with labels \eqref{eq:outer}.}
\KwOutput{An ordering of its movable vertices $M$.}
\If{$M=\varnothing$}{\Return the empty sequence\;}
$A\gets A_*$; $\pi\gets\seq{\ }$\;
\While{$V(F)\setminus A\ne B_*$}{
$p\gets$ the leftmost eligible pin, using \eqref{eq:leftmost}\;
Compute $c,w,a_L,b_L,L,a_R,b_R,R$\;
$\pi_R\gets\seq{\ }$; $\pi_L\gets\seq{\ }$\;
\If{$R\ne\varnothing$}{Construct $F_R$ with labels \eqref{eq:rightlabels}; $\pi_R\gets\Sweep(F_R)$\;}
\If{$L\ne\varnothing$}{Construct $F_L$ with labels \eqref{eq:leftlabels}; $\pi_L\gets\Sweep(F_L)$\;}
$\pi\gets\pi\cat\seq{p}\cat\pi_R\cat\pi_L$\;
$A\gets A\cup\{p\}\cup R\cup L$\;
}
\Return $\pi$\;
\end{algorithm}

The order is \emph{pin, right pocket, left pocket}. The orientation of the recursive instances in \eqref{eq:rightlabels} and \eqref{eq:leftlabels} is part of the algorithm. Reflecting the entire construction interchanges left and right.

For clarity, let $k=|A|-3$ at the beginning of a round, and let the two returned orders be $r_1,\ldots,r_q$ and $\ell_1,\ldots,\ell_s$. The elementary prefix sets during this step are
\begin{align}
 W_k&=A,\label{eq:prefix0}\\
 W_{k+1+h}&=A\cup\{p,r_1,\ldots,r_h\}&& (0\le h\le q),\label{eq:prefixR}\\
 W_{k+1+q+h}&=A\cup\{p\}\cup R\cup\{\ell_1,\ldots,\ell_h\}&& (1\le h\le s).
 \label{eq:prefixL}
\end{align}
The next prefix index is $k+1+q+s$. These formulas also cover empty pieces.

\section{Elementary plane-graph facts}\label{sec:elementary}

\begin{lemma}\label{lem:boundarytree}
The boundary tree of a near-triangulation is a tree, and the degree of a boundary-graph face equals the number of boundary chords on its boundary.
\end{lemma}
\begin{proof}
The boundary graph is an outer cycle with noncrossing chords. Adding a chord splits a bounded face and replaces its weak-dual vertex by two adjacent vertices, distributing its old incidences between them. Starting with one vertex proves that the weak dual is a tree. Each chord supplies one dual edge, and outer edges supply none.
\end{proof}

\begin{lemma}[Links and attachment strips]\label{lem:strip}
Suppose $F[A]$ and $F[B]$ partition a $2$-ear instance into induced near-triangulations containing their respective fixed ears.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item A boundary vertex of either side has an induced path of neighbors on the interior side of its outer cycle.
\item The triangles with vertices in both parts form a strip between $P_A$ and $P_B$. Along this strip, the cross-edges occur in an order in which one endpoint advances along one frontier at each step. Consequently, supports of consecutive edges of $P_A$ occur monotonically on $P_B$, and the neighbors in $A$ of a vertex of $P_B$ form an interval of $P_A$.
\item If a vertex $q\in B$ supports every edge of $P_A[x,y]$, then every vertex of $P_A(x,y)$ has $q$ as its only neighbor in $B$.
\item A vertex $x\in A\setminus\{a_0,\alpha,a_1\}$ is on $P_A$ if and only if it has a neighbor in $B$. In particular, an old internal frontier vertex becomes interior after an enlargement of $A$ precisely when all its residual neighbors have been transferred.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), the incident bounded triangles give the neighbor path. An edge between two nonconsecutive neighbors would form a nonfacial triangle with the boundary vertex, contrary to the hypothesis on separating triangles. The same argument applies to either induced side.

For (ii), follow the boundary between the two closed disks, from the outer cross-edge $a_0b_0$ to $a_1b_1$. A mixed triangular face has two vertices in one part and one in the other; crossing it advances the endpoint on the first part's frontier by one edge. There is no branch in this traversal. Both frontiers are simple paths and both parts are disks. Every mixed face is met, since a missed component of the interface would be a closed boundary separating a component of one part from its fixed outer ear. This gives the stated monotone description.

For (iii), the two mixed faces at an internal vertex of the stated interval both use $q$. Its interval of neighbors on the other side begins and ends with $q$, so it has no other residual neighbor.

For (iv), every triangle of $F$ bounds a face, since the outer cycle of $F$ has length six. Thus every bounded face of an induced near-triangulation in $F$ is also a face of $F$. An interior vertex of $F[A]$ has all its incident faces and neighbors in $A$. Conversely, if $x$ is on its outer boundary but not on the outer boundary of $F$, a sector at $x$ lies outside $F[A]$; triangulation of that sector supplies a neighbor outside $A$. Applying the same observation after an enlargement proves the last assertion.
\end{proof}

\begin{lemma}[Initialization and $2$-fan ends]\label{lem:init}
If $M\ne\varnothing$, the initial set $A=A_*$ and the pin in \Cref{alg:sweep} form a round state. The tree of $F[V(F)\setminus A_*]$ is a path rooted at $\rho_B$, and its other end contains the free vertex $p$.

More generally, after deleting either fixed ear, including its two attachment vertices, from a nontrivial $2$-ear instance, the remaining induced near-triangulation has a path as its boundary tree. Its non-root end contains the common neighbor of the deleted attachment vertices.
\end{lemma}
\begin{proof}
Deleting $\alpha,\beta$ leaves a quadrilateral near-triangulation. If this quadrilateral has a chord, its two sides are triangular disks and hence both empty; thus the instance has no movable vertex. In the nontrivial case it is chordless. The bounded face at $a_0a_1$ on the side opposite $\alpha$ has a unique third vertex $p\in M$.

The interior neighbor paths of $a_0$ and $a_1$, after the source ear is deleted, run from $b_0$ to $p$ and from $p$ to $b_1$. They are induced, and their only common vertex is $p$. A second common vertex would give another nonfacial triangle on $a_0a_1$. Their union, together with $b_1\beta b_0$, is the outer cycle of the remaining induced disk. Every chord joins the two neighbor paths. Noncrossing chords between two paths are linearly ordered, so their weak dual is a path; the ear at $\beta$ is one end. No chord is incident with $p$, by the induced-link property. Since $a_0a_1$ is the only initial upper-frontier edge and $p$ is its unique supporter, the leftmost rule selects precisely this vertex. Interchanging the ears proves the last assertion.
\end{proof}

\begin{lemma}[Pin deletion and extreme pieces]\label{lem:pieces}
In a round state, $K_B-p$ is a near-triangulation. Every new chord has one old boundary end and one newly exposed neighbor of $p$. The two families in \Cref{subsec:pieces} are nested. Their extreme pieces are disjoint, avoid the fixed ears, and have no edges between them. Moreover,
\[
 K_B-(\{p\}\cup L\cup R)
\]
is a near-triangulation whose boundary chords are the old boundary chords of $K_B$, except possibly the chord $e$ preceding its terminal face $\mu$. The chord $e$ disappears if and only if the terminal disk before the round is the facial triangle $abp$, where $e=ab$. In this case $L=R=\varnothing$ and only $p$ is transferred.
\end{lemma}
\begin{proof}
The pin is not a chord-end. Deleting it replaces its two incident outer edges by its induced interior neighbor path. No vertex of that path, apart from its ends, was on the old outer cycle. Otherwise the edge from $p$ to that vertex would have been a chord. The new outer boundary is consequently a cycle.

Work inside the disk represented by $\mu$, whose unique chordal side is $e$. There are no chords between its old boundary vertices. The exposed neighbor path has no chord either. A new chord must therefore join the two types of vertices. Its old end is not adjacent to $p$, since otherwise it would make a nonfacial triangle with $p$.

On each side of $p$, the chords join the old boundary chain to the exposed neighbor chain. Noncrossing makes their cut-off disks nested. The shortest complementary arc through $\beta$ selects the largest cut-off disk. The left and right cut-off disks have disjoint interiors. An edge between their interiors would cross one of their defining cycles. They lie on the leaf side of $e$ and avoid the fixed ear.

Removing both pieces and $p$ replaces their old boundary arcs by their gates $a_Lb_L,a_Rb_R$ and the remaining interval of the neighbor path of $p$; a coincident pair $a_L=b_L$ or $a_R=b_R$ contributes a zero-length path. This is a simple outer cycle. If $b_L=b_R$, the middle neighbor interval consists of that one vertex, which is retained; the two pockets still have disjoint vertex sets. Every new chord is removed with a piece or becomes a new outer edge. No old chord-end is removed. All old chords remain chords except possibly $e$. It becomes an outer edge exactly when no vertex of its old terminal disk other than its ends remains. A nonempty pocket retains its new gate end $b_L$ or $b_R$, which is an old interior vertex of $K_B$, so no pocket can be nonempty in that event. With both pockets empty, every interior neighbor of $p$ remains; hence the only lower neighbors of $p$ are $a,b$. The induced-link property gives the edge $ab$, and the triangle $abp$ is facial. Conversely, deleting the free vertex $p$ of this terminal triangle plainly exposes $ab$.
\end{proof}

Except when the terminal triangle is deleted, the boundary tree of $K_B-p$ consists of the old path, with two possibly empty paths of new chords at its terminal region. In particular its maximum degree is at most three. After either one of these arms is removed, the remaining boundary tree is a path. We will also use this description in the lifting proof.

\section{Protected left-combed states}\label{sec:protected}

We strengthen the boundary-tree conditions by recording how the pin meets the growing frontier and how the residual side supports each tooth.

Let $e=ab$ be the chord preceding the terminal face $\mu$ of $\BT(K_B)$, with $a$ preceding $b$ on $P_B$. Let $D_\mu$ be the closed terminal disk, including its gate ends $a,b$. Let $\BT(K_A)$ be a left comb rooted at $\rho_A$, with active mark $\lambda$. Every leaf $h\notin\{\rho_A,\lambda\}$ is the end of a tooth. Write $y_h$ for its attachment to the spine; thus $y_h$ is a branching vertex or is $\lambda$. Let $d_h$ be the first free boundary vertex incident with $h$ on $P_A$.

If $y_h$ is a branching vertex, let $c_h$ be the right-hand end on $P_A$ of the chord dual to the spine edge from $y_h$ toward $\lambda$. Equivalently, it is the first chord-end of $y_h$ on returning from the $\lambda$-side before entering the tooth toward $h$. This specifies the corner, including when two chordal sides share an endpoint. If $y_h=\lambda$, put $c_h=w$.

\begin{definition}\label{def:protected}
A round state is \emph{protected} if it has a mark $\lambda$ with the following properties.
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item Every edge of $P_A$ is supported by a vertex of $D_\mu$. Thus only the terminal residual disk supports the growing frontier.
\item $\BT(K_A)$ is a left comb rooted at $\rho_A$, with active mark $\lambda$, and $p$ supports an edge incident with $\lambda$.
\item If $\lambda$ is a leaf, $p$ has a free neighbor $z$ incident with $\lambda$ such that no vertex of $P_A(c,z)$ is incident with a branching face. If $\deg(\lambda)=2$, $p$ supports precisely one edge, necessarily $cw$, incident with $\lambda$, and no vertex of $P_A(a_0,w)$ is incident with a leaf.
\item For every tooth ending at $h$, the vertex $c_h$ precedes $d_h$ on $P_A$, and a vertex $q_h\in B$ supports every edge of $P_A[c_h,d_h]$.
\end{enumerate}
\end{definition}

All support conditions refer to edges of the current instance $F$.

\begin{lemma}[The initial support interval]\label{lem:firstsupport}
In a round state satisfying (C1), the leftmost rule \eqref{eq:leftmost} implies
\begin{equation}\label{eq:initialsupport}
 \text{every edge of $P_A[a_0,c]$ is supported by $a$.}
\end{equation}
\end{lemma}
\begin{proof}
Read the supporters of consecutive upper-frontier edges in their order. By the strip lemma this word is nondecreasing along the boundary chain of the terminal disk, from $a$ to $b$. Its only possible chord-ends are $a,b$. Every supporter strictly before $p$ would therefore be an eligible free vertex unless it is $a$. By the choice of $p$, all edges before its first neighbor $c$ are consequently supported by $a$. The interval of upper neighbors of $p$ begins with the first upper edge that it supports, so this is exactly \eqref{eq:initialsupport}.
\end{proof}

We will use \eqref{eq:initialsupport} without including it as a separate invariant.

\begin{lemma}[Protected-tooth absorption]\label{lem:absorb}
In a protected round state, the induced graph
\[
 K_p:=F[A\cup\{p\}]
\]
has a left-combed boundary tree. The face $\eta_p$ incident with both new frontier edges $cp$ and $pw$ is a leaf of that tree, and all its branching vertices lie on the path from $\rho_A$ to $\eta_p$.

More generally, suppose $S\subseteq R$ and $K=F[A\cup\{p\}\cup S]$ is a near-triangulation whose frontier is obtained from that of $K_p$ by replacing $pw\cup P_A[w,r]$ by a $p$--$r$ path with interior in $S$, where $r$ follows $w$. Let $E_0$ consist of the edges of $\BT(K_p)$ dual to chords of $K_p$ that are no longer boundary chords of $K$. The subgraph with edge set $E_0$ and vertex set consisting of its endpoints together with $\eta_p$ is a pendant subtree $X$, with
\[
 |\delta_{\BT(K_p)}(V(X))|=1.
\]
Here $\delta_T(Y)$ denotes the edges of $T$ with exactly one end in $Y$, and $X=\{\eta_p\}$ is allowed. Every old tooth whose attachment is absorbed into $X$ is absorbed in its entirety; an old tooth whose attachment is not reached is unchanged.
\end{lemma}
\begin{proof}
The strip description shows that adding $p$ replaces $P_A[c,w]$ by $cpw$. When $c,w$ are consecutive, a new triangular leaf $\eta_p$ is attached to the face incident with $cw$. By (C2) and (C3), this is $\lambda$. If $\lambda$ has degree $2$, its old continuation becomes a right tooth and the new leaf extends the spine. In all other consecutive cases the spine simply extends through a vertex of degree at most $2$.

Suppose $c,w$ are not consecutive. By (C3), $\lambda$ is a leaf, the deleted open frontier interval meets its face, and its entry to that face crosses no branching face. Replacing the boundary interval $P_A[c,w]$ by $cpw$ makes precisely its internal vertices cease to be boundary vertices. In the boundary tree this contracts the chords having an end in $P_A(c,w)$, into the new face incident with $cp$ and $pw$. These faces form a connected subtree. One way to see the connectivity is to regard a chord $xy$, with $x$ before $y$ on $P_A$, as the gate of the interval $P_A[x,y]$ away from the root ear. Such intervals are nested or have disjoint interiors. A chord whose two ends are retained either separates the whole replaced open interval from its other side, or separates none of it; it cannot divide the contracted region into two parts. We now check which edges can leave this subtree.

If $y_h$ is a branching vertex, let $s_hc_h$ be its chord toward $\lambda$, with $s_h$ preceding $c_h$ on $P_A$. We claim that
\[
 s_h\le c<c_h
\]
in frontier order. When $\lambda$ is a leaf, the free vertex $z$ in (C3) lies strictly between $s_h$ and $c_h$, and $c\le z$. Since $s_h$ is incident with a branching face, (C3) gives $s_h\le c$. When $\lambda$ has degree $2$, the supported edge $cw$ lies on the $\lambda$-side of this chord, giving $s_h\le c<w\le c_h$. Thus the left end $s_h$ is retained. The same conclusion holds during the subsequent right transfer, whose left contact remains $c$.

Start at the terminal spine region containing $\lambda$ and move rootward through the contracted subtree. Passing a degree-$2$ spine vertex leaves just the next spine edge as a possible exit. At a branching spine vertex $y_h$, a second possible exit would be its tooth toward $h$. To reach $y_h$ by contraction, its spine-side chord $s_hc_h$ must disappear. As $s_h$ is retained, $c_h$ must become an interior vertex of the enlarged prefix. But $c_h$ is adjacent to its protector $q_h$, by (C4). Hence $q_h$ has been transferred as well. An untransferred neighbor would keep $c_h$ on the frontier.

Root the tooth at $y_h$. Its successive chord gates have nested boundary intervals; their left ends occur in $P_A[c_h,d_h)$, before the first free vertex of its terminal leaf. Thus every chord of the tooth has an end in this interval. Every vertex of the open interval $P_A(c_h,d_h)$ has $q_h$ as its only neighbor in the old residual side, by \Cref{lem:strip}(iii). After $q_h$ is transferred these vertices become interior, and $c_h$ is already interior. Thus every chord along the tooth is contracted. This argument includes a protecting interval consisting of a single edge; it does not require an internal vertex of that interval. Successively along the spine, the contracted subtree therefore has just its rootward exit. Its merged face, incident with $cp$ and $pw$, is $\eta_p$ and has degree $1$.

For the further right transfer, the same argument starts at $\eta_p$ and continues along the contour to $r$. If the old mark had degree $2$, its continuation is the first tooth encountered; its protecting interval starts at $w$. Because $r$ is strictly beyond $w$, the vertex $w$ becomes interior, forcing the transfer of that tooth's protector. The same argument absorbs the tooth before there can be a second exit. At every subsequent branching vertex the preceding paragraph applies. Absorbing a degree-$2$ vertex preserves one exit. Absorbing a degree-$3$ vertex together with its complete tooth also preserves one exit. The root ear is never absorbed, since $a_0,a_1$ are retained and its gate cannot disappear. Hence the contracted region has exactly one rootward exit, not merely at most one. The same interval description shows that an old tooth whose attachment is not reached is unchanged. The replaced interval cannot reach its left bank without first passing the right end $c_h$ of the spine-side gate. This proves the assertions about pendant subtrees and complete teeth.
\end{proof}

\begin{lemma}[The auxiliary disks]\label{lem:caps}
In a protected round state, each recursive instance defined in \Cref{subsec:calls} is a $2$-ear instance with the indicated movable set and has fewer movable vertices than $F$. For either nonempty piece, after all its movable vertices have been transferred, its source-side boundary tree is a path. The non-root end of that path contains the free common neighbor $d_L$ of $a_L,b_L$ in $L$, or $d_R$ of $a_R,b_R$ in $R$.
\end{lemma}
\begin{proof}
The pieces and the pin are disjoint movable sets by \Cref{lem:pieces}; in particular each piece is smaller than $M$.

For the left side, \eqref{eq:initialsupport} and monotonicity of the strip imply that vertices of $L$ have no old-prefix neighbor before $c$. They have none after $c$ either, since they precede $p$ on the opposite frontier and $p$ is adjacent to $c$. Hence their only possible old-prefix neighbor is $c$. The strip from $a_L$ to $p$ is a genuine fan at $c$, including the edge $ca_L$. This proves the quadrilateral boundary $cpb_La_Lc$ and shows that all its edges belong to $F$.

On the right, the old-prefix contacts may advance beyond $w$. Attach a fan with apex $w$ to the disk bounded by $P_B[p,a_R]\cup a_Rb_Rp$, along the boundary path $P_B[p,a_R]$. Its outer cycle becomes $pwa_Rb_Rp$. All old neighbors of $w$ in this disk are on the fan base. Every other pocket vertex was interior to $K_B$ and hence has no neighbor in $A$. The base is induced because it is a subpath of the chordless terminal-cell boundary. Consequently, a triangle containing $w$ uses two consecutive base vertices and is a fan face. Every triangle not containing $w$ is a face of the original pocket disk. This proves that the augmented right disk has no separating triangle. The left disk is obtained by the same construction with its already present fan at $c$.

Both constructions glue triangulated disks along a boundary path, so their outer boundaries are the stated cycles and all their bounded faces are triangles. The four corners are distinct whenever the pocket is nonempty. A new chord has a genuinely new end $b_L$ or $b_R$, and its old end is not adjacent to $p$.

Adding the two degree-$2$ ears gives the stated instances. The final source-side path assertion is \Cref{lem:init}, applied with the two ears interchanged. Its frontier consists of two induced neighbor chains of the target gate's ends, meeting at $d_L$ or $d_R$. No chord is incident with that common neighbor.
\end{proof}

\section{Lifting recursive prefixes}\label{sec:lifting}

This is the step for which the left-combed invariant is essential.

\begin{lemma}[Corner paths and contraction]\label{lem:corner}
Let $K$ have a left-combed boundary tree $T$ rooted at an ear $x\gamma y$. The vertices of $T$ incident with $y$ form a path $J$ beginning at the root $\rho$. This path contains at most one branching vertex.

For every initial subpath $J_0$ of $J$ containing $\rho$,
\begin{equation}\label{eq:cornercut}
 |\delta_T(V(J_0))|\le2,
\end{equation}
Contracting $J_0$ and adjoining a new root leaf at the contracted vertex yields a left comb, with the inherited plane order.
\end{lemma}
\begin{proof}
The chords incident with $y$ are consecutive in its rotation. Their dual edges, with the intervening faces, form a path starting at the root ear. This is the rightmost root path. Each of its gates has $y$ as the final endpoint on the frontier. At a branching vertex of the comb spine, its rightmost continuation enters the right tooth. That tooth is a path, so $J$ has no second branching vertex.

Since $J_0$ is a tree,
\[
 |\delta_T(V(J_0))|
 =\sum_{z\in V(J_0)}\deg_T(z)-2\bigl(|V(J_0)|-1\bigr)
 =2+\sum_{z\in V(J_0)}(\deg_T(z)-2).
\]
The root contributes at most $-1$, at most one vertex contributes $1$, and all other contributions are nonpositive. This proves \eqref{eq:cornercut}, including the $1$-vertex case. Thus the contracted vertex has degree at most $3$ after the new root edge is added.

If $J_0$ contains no branching vertex, the original spine is shortened at its root end. If it contains a branching vertex, every later branching vertex remains on the left continuation from the contracted vertex, while the other continuation is a path on the right. In either case the resulting tree is a left comb.
\end{proof}

\begin{lemma}[Right lifting]\label{lem:rightlift}
Let $(A,p)$ be protected, with $R\ne\varnothing$. Suppose $S\subseteq R$ satisfies
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $F_R[\{p,\alpha_R,w\}\cup S]$ is a near-triangulation with a left-combed boundary tree rooted at its source ear;
\item $F_R[\{a_R,\beta_R,b_R\}\cup(R\setminus S)]$ is boundary-subcubic.
\end{enumerate}
Then
\[
 F[A\cup\{p\}\cup S]
 \quad\text{and}\quad
 F[B\setminus(\{p\}\cup S)]
\]
are boundary-subcubic, and the first has a left-combed boundary tree rooted at $\rho_A$.

When $S=R$, the face $\eta$ of the first boundary graph incident with $cp$ has degree at most $2$, lies on its left spine, and every branching vertex lies on the root-to-$\eta$ path. The continuation beyond $\eta$, if nonempty, is a path.
\end{lemma}
\begin{proof}
For $S=\varnothing$, the assertion follows from \Cref{lem:absorb,lem:pieces}. Suppose $S\ne\varnothing$, and put
\[
 D=F_R[\{p,\alpha_R,w\}\cup S],\qquad T_D=\BT(D),
 \qquad T_p=\BT(K_p).
\]
The neighbors of $w$ in $D-\alpha_R$ form an induced path
\[
 Z=z_0z_1\cdots z_j,\qquad z_0=p.
\]
It is an initial interval of the fan base in $F_R$. The link is connected, contains $p$, and has no gaps because $D$ is induced. Let $U$ be the $p$--$z_j$ boundary path of $D-\alpha_R$ avoiding $w$.

Let $r$ be the last vertex of $P_A$ adjacent in $F$ to $\{p\}\cup S$. The attachment strip shows that $r$ is adjacent to $z_j$ and does not precede $w$. The upper parent frontier is exactly
\begin{equation}\label{eq:liftfrontier}
 P_A[a_0,c]\cup cp\cup U\cup z_jr\cup P_A[r,a_1].
\end{equation}
Indeed, the child fan is replaced by the actual strip between $P_A[w,r]$ and $Z$. The interiors of the constituent paths in \eqref{eq:liftfrontier} are disjoint. The portion enclosed by the old and new frontiers consists of the child disk and this triangulated strip, with the artificial fan removed. It contains exactly the vertices added to $A$, and every bounded face is a face of $F$. This proves that the upper induced graph is a near-triangulation. The lower graph is obtained by inserting the child suffix along $a_Rb_R$ in place of the right arm of $K_B-p$; it is likewise a near-triangulation. Their triangles are nonseparating because they are triangles of $F$.

\paragraph{The lower boundary tree.}
Remove the right arm from $\BT(K_B-p)$. The remaining tree is a path, consisting of the old path and the left arm when present. Its face at $a_Rb_R$ has degree at most $2$. Remove the target-ear leaf from the child's lower boundary tree and join its former neighbor to this face. This replaces the child root incidence by the parent incidence, leaving every child degree unchanged and increasing the parent attachment degree by one. If the child suffix consists only of its ear, no edge is added. Hence the lower boundary tree is subcubic.

\paragraph{The upper boundary tree.}
We describe its chords before counting degrees. Let $\sigma$ be the source-ear vertex of $T_D$, and let $J$ be its corner path at $w$. First identify $\sigma$ with the leaf $\eta_p$ of $T_p$; this is the boundary-tree operation for gluing the child along $pw$.

If $r=w$, the attachment strip has not advanced along the old upper frontier. Every selected fan edge is an edge of $F$, so the identification just described is the entire operation. The two left spines concatenate.

Suppose $r$ follows $w$. The old vertex $w$ is then interior to the parent prefix. By \Cref{lem:absorb}, the old vertices of $T_p$ merged by the replacement form a pendant subtree $X$ containing $\eta_p$, and
\begin{equation}\label{eq:oldcut}
 |\delta_{T_p}(V(X))|=1.
\end{equation}
For the child, the neighbors of $r$ on $Z$ form a final interval. A child chord $wz_h$ is replaced by the parent chord $rz_h$ exactly when $rz_h\in E(F)$; otherwise its dual edge is contracted. Thus the retained incidences form a final interval of the corner path $J$, and the contracted part is an initial subpath $J_0$ containing $\sigma$. In particular, the gate $pw$ is contracted. $r$ follows the last old upper neighbor of $p$, so $pr\notin E(F)$.

Every child chord not incident with $w$ remains a chord, because both ends remain on $U$ in \eqref{eq:liftfrontier}. Every old chord outside the absorbed subtree remains unchanged. There are no further chords. An old upper vertex in $P_A(c,r)$ is no longer on the boundary, and an edge from a retained old upper vertex to $U$ belongs to the strip and, apart from the two frontier edges, is one of the surviving edges $rz_h$. Thus the upper boundary tree is precisely the tree obtained by the stated identification and contraction of $X\cup J_0$.

Its merged vertex has degree
\begin{equation}\label{eq:mergeddegree}
 |\delta_{T_p}(V(X))|+|\delta_{T_D}(V(J_0))|
 \le 1+2=3
\end{equation}
by \Cref{lem:corner} and \eqref{eq:oldcut}. Every other vertex keeps its old degree. The same quotient description proves the comb property. Contracting $X$ shortens the old active spine and removes complete teeth, leaving a leaf at the attachment. By \Cref{lem:corner}, the contracted child corner attaches as a left comb at that leaf. Retained old branches are rootward of every new branch, and all teeth lie on the right.

Finally, if $S=R$, then $T_D$ is a path by \Cref{lem:caps}. Every initial segment of this path containing its root has at most one edge leaving it. Replacing the second term of \eqref{eq:mergeddegree} by this bound shows that the face at $cp$ has degree at most $2$. All old branches lie rootward of that face, and its remaining continuation is a path. The same conclusion follows directly from the gluing description when $r=w$.
\end{proof}

\begin{remark}\label{rem:whycomb}
The left-combed hypothesis is used in \eqref{eq:cornercut}. Subcubicness alone does not bound the number of branching vertices on the corner path, and hence does not give the required bound on the merged face.
\end{remark}

\begin{lemma}[Left lifting]\label{lem:leftlift}
Let $(A,p)$ be protected, with $L\ne\varnothing$. Suppose $S\subseteq L$ satisfies
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $F_L[\{c,\alpha_L,p\}\cup S]$ is a near-triangulation with a left-combed boundary tree rooted at its source ear;
\item $F_L[\{a_L,\beta_L,b_L\}\cup(L\setminus S)]$ is boundary-subcubic.
\end{enumerate}
After the whole right piece has been transferred, the graphs
\[
 F[A\cup\{p\}\cup R\cup S]
 \quad\text{and}\quad
 F[B\setminus(\{p\}\cup R\cup S)]
\]
are boundary-subcubic, and the first has a left-combed boundary tree.
\end{lemma}
\begin{proof}
If $R=\varnothing$, use $K_p$ and $\eta_p$ in place of the completed right transfer. Otherwise use the final assertion of \Cref{lem:rightlift}. In either case the growing tree has a face $\eta$ incident with $cp$ of degree at most $2$, all its branches are rootward of $\eta$, and its continuation beyond $\eta$ is a path.

By \Cref{lem:caps}, the left cap uses only actual edges and vertices of $L$ have no old-prefix neighbor other than $c$. The child prefix minus $\alpha_L$ therefore glues along $cp$. For a nonempty child prefix $S$, removing its root ear and joining the remaining tree adds one incidence at $\eta$ and preserves all other child degrees. For $S=\varnothing$, the child contributes only the already present edge $cp$, and no incidence is added. The child left spine becomes the new continuation of the old spine; the old path beyond $\eta$ becomes a right tooth. This proves the comb and degree assertions, including the case in which the child prefix contains no movable vertex.

On the residual side, the right arm has already disappeared. Replace the left arm by the child suffix along $a_Lb_L$. The same edge-gluing count as in \Cref{lem:rightlift} gives maximum degree at most $3$. These are gluings of disks along boundary edges, so both induced sides remain near-triangulations.
\end{proof}

\section{Preservation of protected states}\label{sec:macro}

The next-pin formula below will be useful in the invariant proof. Write $X^+$ for the chord-ends of $F[B^+]$. In a nonterminal next state the rule will give
\begin{equation}\label{eq:pin}
 p^+=
 \begin{cases}
 a_L,&a_L\notin X^+,\\
 b_L,&a_L\in X^+\text{ and }b_L\notin X^+,\\
 b_R,&a_L,b_L\in X^+.
 \end{cases}
\end{equation}
We establish this formula and the existence of the next eligible pin simultaneously.

\begin{proposition}\label{prop:macro}
The initial state is protected. From every protected nonterminal round state the update \eqref{eq:update} produces either the terminal pair or another protected state with the pin \eqref{eq:pin}.
\end{proposition}
\begin{proof}
Initially the growing tree has one vertex, marked $\lambda=\rho_A$. The pin supports its only frontier edge $a_0a_1$ and lies in $D_\mu$, proving (C1) and (C2). Moreover $c=a_0$, so (C3) holds with the free neighbor $a_0$, and (C4) is vacuous. The remaining assertions follow from \Cref{lem:init}.

Consider the update that transfers both complete pockets, without ordering their vertices. The auxiliary instances exist by \Cref{lem:caps}. Each completed child source graph has a path as its boundary tree, and each completed child suffix is its fixed target triangle. Thus the hypotheses of \Cref{lem:rightlift,lem:leftlift} hold for the completed children independently of any recursive ordering. Those lemmas and \Cref{lem:absorb} show that $F[A^+]$ is a near-triangulation with a left-combed boundary tree. The lower graph and its path tree follow from \Cref{lem:pieces}. Let $X^+$ be its chord-ends.

We verify the new mark, pin, and support conditions. Let $r$ be the last old-frontier vertex adjacent to $\{p\}\cup R$; thus $r=w$ when $R=\varnothing$. For a nonempty left or right piece, keep the notation $d_L,d_R$ of \Cref{lem:caps}. The newly exposed growing frontier has, in order,
\begin{equation}\label{eq:supportchains}
 P_A[a_0,c],\quad
 \underbrace{c\cdots d_L}_{a_L}\ 
 \underbrace{d_L\cdots p}_{b_L},\quad
 \underbrace{p\cdots d_R}_{b_R}\ 
 \underbrace{d_R\cdots r}_{a_R},\quad P_A[r,a_1].
\end{equation}
A subscript records the vertex supporting every edge of that chain. An empty piece is replaced by the corresponding single edge $cp$ or by the unsplit right attachment. Formula \eqref{eq:supportchains} follows from the two induced gate-neighbor chains and the attachment strip. It also identifies the first neighbor of each prospective pin.

Condition (C1) is preserved as follows. Unchanged growing-frontier edges keep their old, untransferred supporters, and new frontier edges have the gate supporters displayed in \eqref{eq:supportchains}. All of these lie in the untransferred part of $D_\mu$. If $e$ remains a chord, this is the new terminal disk. If $e$ becomes an outer edge, only $a,b$ remain from that disk, and both belong to the next terminal region (unless the residual side is terminal).

\smallskip
\noindent\textbf{Case~1.} The old terminal chord disappears.
By \Cref{lem:pieces}, this happens only when the old terminal disk is the facial triangle $abp$. There are no pockets, and only $p$ is transferred. By (C1), the old frontier was supported by $a,p,b$; after the transfer the new frontier is supported only by $a,b$. The two support chains are the induced neighbor chains of $a$ and $b$, meeting at their unique common neighbor $p$ on the growing side. They run from $a_0$ to $p$ and from $p$ to $a_1$. Every upper chord joins the two chains, so the new upper boundary tree is a path. Mark its non-root end, incident with the free vertex $p$.

If the lower graph is its fixed ear, the algorithm stops. Otherwise its new terminal gate is distinct from $ab$ and can share at most one end with it. At least one of $a,b$ is therefore free in the new terminal cell. Both support a nonempty upper chain. They are the only upper supporters, so the leftmost rule chooses $a$ if it is free, and $b$ otherwise, in agreement with \eqref{eq:pin}. If it chooses $a$, its first upper neighbor is $a_0$; if it chooses $b$, its first upper neighbor is $p$ and the new terminal gate has left end $a$. This proves \eqref{eq:initialsupport}. The upper tree is a path, the marked end has the free neighbor $p$, and there are no teeth beyond the mark. Conditions (C2), (C3), and (C4) follow. Condition (C1) holds because $a,b$ belong to the next terminal cell.

\smallskip
\noindent\textbf{Case~2.} The terminal chord remains.
Its ends $a,b$ remain the terminal gate. All other old chords remain, and there are no new residual chords. In particular a genuinely new end $b_L$ or $b_R$ is free. An old end $a_L$ can be a chord-end only when $a_L=a$.

We distinguish three subcases.

\smallskip
\noindent\textbf{Case~2.1.} $L\ne\varnothing$. Then $b_L$ is free. The first new nonempty support chains have supporters $a_L,b_L$, in that order. All earlier support is by $a$. Therefore the leftmost rule chooses $a_L$ if it is free and $b_L$ otherwise, exactly as in \eqref{eq:pin}. Mark the unique face incident with $d_L$. It is the end of the newly attached left path. If $p^+=a_L$, its first growing neighbor is $c$; if $p^+=b_L$, its first growing neighbor is $d_L$ and $a_L=a$. The support labels in \eqref{eq:supportchains} establish \eqref{eq:initialsupport}. The mark is a leaf and $d_L$ is a free neighbor of the pin. The intervening left chain is part of a path attached beyond all earlier branches, proving (C3).

\smallskip
\noindent\textbf{Case~2.2.} $L=\varnothing$ and $a_L\notin X^+$. The edge $cp$ is supported by $a_L$ and all preceding support is by $a$, so the leftmost rule gives $p^+=a_L$. Mark the face $\eta$ incident with $cp$. It has degree at most $2$ by the completed-right assertion of \Cref{lem:rightlift}, or by \Cref{lem:absorb} if $R$ is empty. Its rootward path contains every branch. Since the terminal chord persists, $a_L\ne a$, and strip monotonicity shows that its only growing neighbors are $c,p$. Thus the pin supports precisely $cp$, and \eqref{eq:initialsupport} is unchanged. If $\eta$ has degree $2$, every non-root leaf is incident only with the new frontier from $p$ to $a_1$. Indeed, the chord-interval description in \Cref{lem:absorb} places each surviving old tooth beyond its retained right-hand spine corner, and the new right leaf lies beyond $p$. The old terminal leaf, if retained, is no longer a leaf. The root ear meets the frontier only at $a_0,a_1$. Hence no vertex of the open new-frontier interval from $a_0$ to $p$ is incident with a leaf, as required in (C3). If it is a leaf, $p$ is free on it and the open interval from $c$ to $p$ is empty, giving the leaf case of (C3).

\smallskip
\noindent\textbf{Case~2.3.} $L=\varnothing$ and $a_L\in X^+$. Then $a_L=a$. The only exposed lower vertices between $b_L$ and $b_R$ other than their ends were interior vertices of the old lower graph; their only upper neighbor is $p$, so they support no upper edge. Thus the next possible supporter is $b_R$. This vertex is free. For a nonempty right piece this is because it is new. If the right piece is empty and $b_R$ were also a chord-end, the two old boundary neighbors of $p$ would be $a,b$. The triangle $apb$ would either separate the remaining terminal disk or show that the terminal chord should already have disappeared. Both are impossible here. The leftmost rule therefore chooses $p^+=b_R$, establishing the last line of \eqref{eq:pin}.

For $R\ne\varnothing$, mark the face incident with $d_R$; for $R=\varnothing$, mark the face incident with $wp$. This is the non-root end of the newly appended path. The first growing neighbor of $b_R$ is $p$. The path from $a_0$ to $p$ is supported by $a$, by \eqref{eq:initialsupport} and the face $acp$. This gives \eqref{eq:initialsupport}. The free neighbor $d_R$, or $p$ in the empty case, establishes (C3); the intervening right path has no branching face.
\smallskip
In every case the chosen pin supports an edge at the new mark and has two growing neighbors. The candidates lie on the residual frontier, so none is $\beta$; the other two fixed vertices $b_0,b_1$ are chord-ends in every nonterminal residual disk. The selected free vertex is therefore movable.

It remains to verify (C4), including inherited teeth and a protecting interval of length one. An inherited tooth is either absorbed in its entirety or is unchanged, by \Cref{lem:absorb}. For a surviving tooth its attachment face and the chord on the spine side survive, so its corner $c_h$ and free vertex $d_h$ are unchanged. Its supporting vertex cannot have been transferred. A left-pocket vertex has only the single old-prefix neighbor $c$, so it cannot support a protecting edge. If the protector were the pin or a right-pocket vertex, its adjacency to $d_h$ would advance the replaced old-frontier interval at least to $d_h$. As shown in \Cref{lem:absorb}, $c<c_h<d_h$ for a tooth attached at a branching vertex; for an old continuation, $c_h=w>c$. Thus $c_h$ would be interior to the replaced interval, and the tooth would be absorbed by \Cref{lem:absorb}. Its old supporting vertex therefore still supports the same interval. This argument also covers the old continuation beyond a degree-$2$ mark when it becomes a tooth at a newly branching vertex.

A new tooth can only come from the completed right piece when the new mark stays at $cp$ or moves into the left piece. If that path is wholly absorbed, no new tooth remains. Otherwise let $h$ be its leaf. Its corner is $p$, and its terminal face contains the free vertex $d_R$. The first free vertex $d_h$ of that face therefore lies on the new frontier between $p$ and $d_R$, inclusive of $d_R$ but not of $p$. A surviving tooth makes $p$ a chord-end. The vertex $d_h$ need not equal $d_R$. Every edge from $p$ to $d_R$ is supported by the untransferred vertex $b_R$, by \eqref{eq:supportchains}; hence the subpath from $p$ to $d_h$ has the same supporter. This proves (C4) for the new tooth. These exhaust the possibilities, since both completed caps have path-shaped boundary trees and their attachment creates no other branch. We have also identified the first eligible lower supporter in every case, so the next pin is the one selected by the algorithm. This completes the proof.
\end{proof}

\section{Correctness and the Hamiltonian conclusion}\label{sec:correctness}

\begin{proof}[Proof of \Cref{thm:strong}]
Induct on $m=|M|$. For $m=0$ both induced sides are fixed triangles, so the empty order works.

Assume $m>0$. The round state is initially protected and remains protected until termination, by \Cref{prop:macro}. Every recursive instance has a smaller movable set, by \Cref{lem:caps}. The induction hypothesis therefore supplies child orders whose growing boundary trees are left-combed and whose residual boundary trees are subcubic.

At every elementary right prefix in \eqref{eq:prefixR}, apply \Cref{lem:rightlift}, or the pin-only assertion for an empty right prefix. At every elementary left prefix in \eqref{eq:prefixL}, apply \Cref{lem:leftlift}. These assertions concern the induced subgraphs of the \emph{parent instance}, not graphs retaining artificial fan edges. They show that every elementary prefix has a left-combed boundary tree and that its complement is boundary-subcubic. Completed-round endpoints are covered by \Cref{prop:macro}.

The output contains each movable vertex once. Within a round the pin and two pieces are disjoint; child calls output precisely their pieces. Distinct rounds transfer disjoint sets. Each nonterminal step transfers its movable pin, and the loop stops only when the residual set is $B_*$. Recursion is well-founded because movable sets strictly decrease. Thus the algorithm terminates and its concatenation is the required ordering.
\end{proof}

\begin{theorem}[Dillencourt~\cite{Dillencourt1990}]\label{thm:dillencourt}
A near-triangulation without separating triangles is Hamiltonian if the boundary of every bounded face of its boundary graph contains at most three boundary chords.
\end{theorem}

By \Cref{lem:boundarytree}, this says exactly that every boundary-subcubic near-triangulation is Hamiltonian. The outer face of the boundary graph has no chordal edge, so including it in the condition makes no difference.

\begin{proof}[Proof of \Cref{thm:main}]
Reflect the embedding if necessary so that $Q$ is clockwise. Add $w_1$ behind $u_1u_2$ and $w_2$ behind $u_3u_4$, each with exactly its two indicated neighbors. The resulting $H$ is a $2$-ear instance. The added triangles are faces, $2$-connectivity is preserved, and no new separating triangle is introduced. Its movable set is exactly $I$.

Apply \Cref{thm:strong}. For each prefix index $i$, both induced graphs
\begin{align*}
 H_1^{(i)}&=H[\{u_1,w_1,u_2\}\cup\{v_1,\ldots,v_i\}],\\
 H_2^{(i)}&=H[\{u_3,w_2,u_4\}\cup\{v_{i+1},\ldots,v_t\}]
\end{align*}
are boundary-subcubic. By \Cref{thm:dillencourt}, choose a Hamiltonian cycle in each. Their vertex sets are disjoint. The first cycle uses both edges incident with the degree-$2$ vertex $w_1$; deleting $w_1$ leaves the desired $u_1$--$u_2$ path. Deleting $w_2$ from the second cycle gives the other path. All remaining edges are edges of $G$. A fixed-ear triangle yields a single-edge path, covering the endpoint indices and the case $t=0$.
\end{proof}

\begin{proposition}\label{prop:complexity}
For an $n$-vertex graph in \Cref{thm:main}, the ordering and one pair of the required paths for each index can be constructed in $O(n^2)$ time from a rotation-system representation.
\end{proposition}
\begin{proof}
In a $2$-ear instance with $m$ movable vertices, each round selects one pin and passes two disjoint pockets to smaller instances. The pins over the entire recursion tree are exactly the $m$ movable vertices. There are therefore $m$ rounds in total, counting all calls, and at most $m$ nonempty calls.

A call with $q$ movable vertices has $q+6$ vertices and $O(q+1)$ edges. Reconstructing its two induced frontiers, boundary chords, boundary trees, and support strip takes $O(q+1)$ time by face and edge traversals. The two extreme pocket disks and the child rotation systems can also be found by traversing the corresponding faces, in the same bound. Hence recomputing these objects at every round takes at most $O(m(m+1))$ time. Concatenations of returned orders may be performed by appending to a single output list during a depth-first traversal. The bound allows copies of child instances; no dynamic planar data structure is required.

Dillencourt's construction of a Hamiltonian cycle in a boundary-subcubic near-triangulation takes linear time~\cite{Dillencourt1990}. For each of the $m+1$ indices, construct the two induced graphs by scanning the original graph, apply that construction to each side, and delete the two ears. This costs $O(m+1)$ time per index and $O((m+1)^2)=O(n^2)$ time overall.
\end{proof}

The bound concerns an explicit list of path pairs. The two paths at every index together contain all $n$ vertices, so this list itself has quadratic size. The sweep does not prescribe a local edge update between the paths at successive indices.

\section{Tutte paths and local reductions}\label{sec:classical}

We record the path theorems and elementary consequences used in the
application. For a subgraph $P$ of a graph $T$, a \emph{$P$-bridge}
is either an edge outside $P$ with both ends in $P$, or a component
of $T-V(P)$ together with its incident edges to $P$. Its vertices
in $P$ are its \emph{attachments}. If $C$ is an outer facial walk,
a path or cycle $P$ is \emph{$C$-Tutte} if every $P$-bridge has at
most three attachments, and every $P$-bridge containing an edge
of $C$ has at most two attachments.

\begin{lemma}[{Thomassen~\cite{Thomassen1983}; see Jackson and Yu~\cite[Lemma~1]{JacksonYu2002}}]
\label{classical:tutte-path}
Let $T$ be a connected plane graph with outer facial walk $C$.
Let $x\in V(C)$, let $y\in V(T)\setminus\{x\}$, and let $e\in E(C)$.
If $T$ has an $x$--$y$ path through $e$, then it has a $C$-Tutte
$x$--$y$ path through $e$.
\end{lemma}

\begin{lemma}[{Thomas and Yu~\cite{ThomasYu1994}; see Jackson and Yu~\cite[Lemma~2]{JacksonYu2002}}]
\label{classical:tutte-cycle}
Let $T$ be a $2$-connected plane graph with outer cycle $C$.
Every set of at most three edges of $C$ is contained in a
$C$-Tutte cycle.
\end{lemma}
\begin{proof}
Enlarge the prescribed set to three distinct outer edges if
necessary. Write one of them as $uv$, orient $C$ so that $uCv=uv$,
and denote the other two by $e,f$ in their ensuing order.
The cited $2$-edge theorem gives a $vCu$-Tutte $u$--$v$ path
through $e,f$. Adding $uv$ gives the required cycle. An omitted
bridge containing an outer edge contains an edge of $vCu$, since
$uv$ is already on the cycle, so it has at most two attachments.
\end{proof}

\begin{lemma}\label{classical:disk}
Let $T$ be a near-triangulation with outer cycle $C$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Every $2$-cut consists of the ends of a boundary chord.
\item If $|C|\ge4$ and $T$ has no separating triangle, every
nonempty connected set of strictly interior vertices has at
least four neighbours outside the set.
\item If the ends of an induced subpath of $C$ belong to a
$C$-Tutte path or cycle, then every vertex of that subpath
belongs to the path or cycle.
\item If $C$ is induced, $|C|\ge4$, and $T$ has no separating
triangle, every $C$-Tutte cycle is Hamiltonian.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), let $\{u,v\}$ be a $2$-cut. Each component after its
deletion has a neighbour at both $u$ and $v$, by $2$-connectivity.
The neighbours of an interior vertex occur on a cycle, and the
neighbours of an outer vertex occur on a path between its outer
neighbours. Thus deleting $u$ disconnects the link at $v$ only
if $v$ is outer and $u$ is an internal vertex of its link path.
Interchanging $u,v$ shows that both are outer and $uv$ is a chord.

For (ii), tracing the triangular faces between such a connected
set and the outer face gives, if its neighbourhood has size at
most three, a separating cycle of length at most three. A simple
triangulation has no cycle of length less than three, and a
triangle so obtained has vertices on both sides, a contradiction.

For (iii), suppose an internal segment of the indicated outer
subpath is omitted, and take a maximal such segment. Its two
flanking vertices $a,b$ lie on the Tutte path or cycle. The bridge
containing the segment has exactly these two attachments.
The induced-subpath hypothesis makes $a,b$ nonadjacent. The
Tutte path or cycle therefore has a further vertex, so $\{a,b\}$
is a $2$-cut, contrary to (i).

For (iv), an omitted component meeting $C$ has two attachments
and hence yields a boundary chord by (i). An omitted component
disjoint from $C$ has at most three neighbours, contrary to (ii).
\end{proof}

\begin{corollary}\label{classical:subcubic}
Let $T$ be boundary-subcubic, and suppose $\alpha$ is a degree-$2$
outer vertex with neighbours $a,b$. Then $T-\alpha$ has a
Hamiltonian $a$--$b$ path.
\end{corollary}
\begin{proof}
By \Cref{thm:dillencourt}, $T$ has a Hamilton cycle. It uses both
edges at $\alpha$, whose deletion leaves the required path.
When $T$ is a triangle, this path is the edge $ab$.
\end{proof}

\begin{lemma}\label{classical:quad-path}
Let $T$ be a near-triangulation without separating triangles,
with induced outer quadrilateral $C$. For distinct $x,y\in V(C)$,
the graph $T-(V(C)\setminus\{x,y\})$ has a Hamiltonian
$x$--$y$ path.
\end{lemma}
\begin{proof}
If $x,y$ are adjacent, use an endpoint index of \Cref{thm:main},
with $x,y$ as the two ends of the path receiving every interior
vertex. If they are opposite, the conclusion is the existence
part of Liu and Yu~\cite[Lemma~2.8]{LiuYu2021}. The corner-deleted
graph either is itself the required path or has at least two
such paths. Their exceptional empty quadrilateral with the other
diagonal is excluded by the induced-rim hypothesis.
\end{proof}

\begin{lemma}\label{classical:fourcut}
Every $4$-cut of a $4$-connected plane triangulation induces a
cycle of length four. Its deletion leaves exactly two components,
one on each side of that cycle.
\end{lemma}
\begin{proof}
Let $S$ be a $4$-cut. Each component of $G-S$ has all four
vertices of $S$ as neighbours, since otherwise a set of at most
three vertices separates that component from another one.
There cannot be three components. Contracting them would give
a $K_{3,4}$ minor. Thus there are exactly two, say $H_1,H_2$.

For $s\in S$, its cyclic link has neighbours in both $H_1$ and
$H_2$, and no link edge joins those two sets. In both cyclic
directions they must be separated by other vertices of $S$.
Consequently $G[S]$ has minimum degree at least $2$. Contracting
$H_1,H_2$ and suppressing parallel edges gives a simple planar
graph on six vertices with all eight edges between the two
contracted vertices and $S$. The planar edge bound implies
$|E(G[S])|\le4$. It follows that $G[S]$ is a $4$-cycle.
The two contracted vertices are adjacent to every corner, so
they lie on opposite sides of the cycle. The same holds for
the original components.
\end{proof}

\begin{lemma}\label{classical:low-contract}
Let $G$ be a $4$-connected plane triangulation with at least seven
vertices, and let $u,v$ be adjacent degree-$4$ vertices.
Contracting $uv$ and suppressing parallel edges gives a
$4$-connected triangulation. Every Hamilton cycle of the
contracted graph lifts to a Hamilton cycle of $G$ using $uv$.
In particular, contraction preserves a prescribed order of
marks whenever $u,v$ are unmarked.
\end{lemma}
\begin{proof}
Let $b,d$ be the two common neighbours of $u,v$, and let $s,t$
be their respective other neighbours. The cyclic links give
the edges $bs,sd,dt,tb$. The vertices $s,t$ are distinct, since
otherwise $\{b,d,s\}$ would separate $u,v$ from the remaining
vertices. The edge $bd$ is absent because each link is induced.
If $st$ were present, these six vertices would induce an
octahedron. All eight of its triangles would be facial, since
$G$ is $4$-connected, so it would be the whole graph, contrary
to $|V(G)|\ge7$.

The contracted vertex has induced link $bsdtb$. Its four
triangles are facial, and every other triangle remains facial.
The contracted triangulation is therefore $4$-connected.
At the contracted vertex a Hamilton cycle uses two incidences.
They can be assigned to different ends of $uv$. Only $s$ and
$t$ are exclusive, while $b,d$ are adjacent to both ends.
Inserting $uv$ then gives the required lift. This is the local
contraction used in Liu, Wang, and Yu~\cite[Lemma~4.4]{LiuWangYu2026}.
\end{proof}


\section{Small separators and minimum counterexamples}\label{red:section}

We call four distinct prescribed vertices \emph{marks}.  There are three
cyclic orders of the marks, where an order and its reverse are identified.
An order is \emph{realized} if some Hamilton cycle encounters its marks in
that order.  A vertex of degree $4$ in a triangulation is called
\emph{low}; a vertex of degree at least $5$ is called \emph{high}.
Throughout this section, triangulations are embedded on the sphere.
A closed side of a cycle includes the cycle itself.

We use Theorem~\ref{thm:main} to control the distribution of marks,
and Lemma~\ref{classical:quad-path} when only the endpoints of a
spanning path are prescribed.

\begin{lemma}\label{red:threshold}
Let \(T\) be a near-triangulation with no separating triangle and
induced outer cycle \(apcqa\).  If \(b,d\) are distinct vertices
other than \(a,c\), then
\(T\) has a Hamilton cycle realizing \(a,b,c,d\) and containing
\(pc\) and \(qa\).
\end{lemma}

\begin{proof}
Apply Theorem~\ref{thm:main} with endpoint pairs \((a,p)\) and
\((c,q)\).  Give the interior vertices their indices in the resulting
ordering, and give \(p,q\) the indices \(0,t+1\), respectively, where
\(t\) is the number of interior vertices.  Choose a prefix whose index
is at least the smaller of the indices of \(b,d\) and less than the
larger.  Its two complementary paths separate \(b,d\).  Joining them
by \(pc\) and \(qa\) gives the required cycle.
\end{proof}

We will repeatedly use the following observation.  Suppose two
vertex-disjoint spanning paths have endpoint pairs
\((u_1,u_2),(u_3,u_4)\), and the edges \(u_2u_3,u_4u_1\) join them
into a cycle.  Suppose also that a new marked vertex \(z\) is adjacent
to all four endpoints.  If one path contains exactly one of the other
marks, say \(x\), then inserting \(z\) into either connector gives the
two orders in which \(z\) is not opposite \(x\).  Indeed, if the other
path encounters its two marks as \(y,w\), these insertions give
\(x,z,y,w\) and \(x,y,w,z\).  Consequently, two partitions with
different singleton marks suffice to realize all three orders.
We refer to this as the \emph{$2$-insertion observation}.

\begin{lemma}\label{red:common-neighbours}
An order \(a,b,c,d\) in a $4$-connected triangulation is realized if
\(a,c\) have two common neighbours, or if \(b,d\) have two common
neighbours.
\end{lemma}

\begin{proof}
Let \(p,q\) be common neighbours of \(a,c\), and consider
\(Q=apcqa\).  A $4$-connected triangulation has no \(K_4\), so \(Q\)
has at most one diagonal.  If it has a diagonal, the two triangles
incident with that diagonal on one side are facial.  Delete the
diagonal and take their union as the outer face.
Lemma~\ref{red:threshold} applies to the resulting quadrilateral disk.

Suppose therefore that \(Q\) is induced, with closed sides \(T_1,T_2\).
If \(b,d\) belong to a common closed side, say \(T_1\), use
Lemma~\ref{red:threshold} there.  Replace its edge \(pc\) by the
\(p\)--\(c\) path supplied by Lemma~\ref{classical:quad-path} in
\(T_2-\{a,q\}\).  Otherwise, after interchanging \(b,d\), they lie
strictly in \(T_1,T_2\), respectively.  Take an \(a\)--\(p\) path
through the strict interior of \(T_1\), omitting \(c,q\), and a
\(q\)--\(a\) path through the strict interior of \(T_2\), omitting
\(p,c\).  Their union with \(pc,cq\) is the required cycle.
\end{proof}

\begin{lemma}\label{red:marked-low}
If one mark \(z\) has degree $4$, every order of the four marks is
realized by a Hamilton cycle whose two neighbours at \(z\) are adjacent.
If the other three marks are outside \(N[z]\), either pair of opposite
edges of \(N(z)\) may be fixed as the two possible insertion edges,
and the resulting cycles avoid the other two edges of \(N(z)\).
\end{lemma}

\begin{proof}
Delete \(z\), and apply Theorem~\ref{thm:main} to the induced outer
quadrilateral \(N(z)\).  Join its two paths by the complementary
boundary edges and insert \(z\) into either connector.

Suppose first that some other mark is interior to this disk.  Choose
the adjacent endpoint pairs so that each contains at most one boundary
mark.  The number of marks on the growing path starts at most one,
ends at least two, and changes by at most one.  Choose a cut with one
mark and a later cut with two.  The singleton of the first growing
path remains on that side, so differs from the singleton of the
second shrinking path.  The $2$-insertion observation applies.
If all three other marks are boundary vertices, write the boundary
as \(a,b,c,r\), with \(r\) unmarked.  The divisions
\(\{a,b\}\mid\{c,r\}\) and \(\{b,c\}\mid\{r,a\}\) have different
singleton marks and give the same conclusion.

When all three other marks are interior, either endpoint pairing
works.  At both selected cuts each path contains an internal mark,
and hence cannot use its own endpoint edge.  This proves the last
assertion.
\end{proof}

\begin{lemma}\label{red:marked-edge}
Every order of a quartet containing an adjacent pair is realized.
\end{lemma}

\begin{proof}
Let \(a,b\) be adjacent marks, and let \(p,q\) be the facial apices of
\(ab\).  The graph \(T=G-\{a,b\}\) is $2$-connected, and its outer
cycle consists of the two \(p\)--\(q\) neighbour paths of \(a,b\).
These paths are induced and meet only at \(p,q\), since every triangle
of \(G\) is facial.  Also \(pq\notin E(G)\), since \(G\) has no \(K_4\).
An outer Tutte \(p\)--\(q\) path exists by
Lemma~\ref{classical:tutte-path}; choose a prescribed edge on either
outer \(p\)--\(q\) arc.  That arc verifies the edge-path existence
hypothesis.  The path has at least three vertices.  Its two induced
outer arcs, and then all interior vertices, belong to it by
Lemma~\ref{classical:disk}.

Joining this path to \(ab\) in the two possible orientations gives
the two orders in which \(a,b\) are consecutive marks.  The order
in which they are opposite follows from
Lemma~\ref{red:common-neighbours}, using \(p,q\).
\end{proof}

\begin{lemma}\label{red:quad-orders}
Let \(Q\) be an induced separating quadrilateral in a $4$-connected
triangulation.  Every order is realized in either of the following
cases.
\begin{enumerate}
\item two marks are opposite corners of \(Q\);
\item each strict side of \(Q\) contains two marks.
\end{enumerate}
Moreover, every order is realized if two marks are neighbours of the
same low vertex.
\end{lemma}

\begin{proof}
For (1), write \(Q=apcqa\), with \(a,c\) marked, and let \(b,d\) be
the remaining marks.  Their order with \(a,c\) opposite follows from
Lemma~\ref{red:common-neighbours}.  If \(b,d\) belong to the same
closed side, take a \(p\)--\(q\) path spanning that side minus
\(\{a,c\}\), and an \(a\)--\(c\) path spanning the other side minus
\(\{p,q\}\), by Lemma~\ref{classical:quad-path}.  Join them by
\(ap,cq\), or by \(aq,cp\).  These give the other two orders.
If \(b,d\) lie strictly on opposite sides, concatenate an
\(a\)--\(p\) path through the \(b\)-side and a \(p\)--\(c\) path
through the \(d\)-side, and close with \(cq,qa\).  This gives
\(a,b,d,c\).  The corresponding \(c\)--\(q\) and \(q\)--\(a\)
paths, closed with \(ap,pc\), give \(a,c,b,d\).

For (2), write \(Q=u_1u_2u_3u_4u_1\).  On the first side apply
Theorem~\ref{thm:main} with endpoint pairs
\((u_1,u_2),(u_3,u_4)\), separating its two marks.  On the other
side use \((u_2,u_3),(u_4,u_1)\), again separating its marks.
The four paths form one cycle, giving the side-alternating order.
For the other two orders, take an opposite-corner path through each
side, with endpoint pairs \((u_1,u_3)\) and \((u_2,u_4)\).
Join them using \(u_1u_2,u_3u_4\), or \(u_1u_4,u_2u_3\).

For the last assertion, adjacent marked neighbours are covered by
Lemma~\ref{red:marked-edge}; nonadjacent marked neighbours are
opposite corners of the induced quadrilateral around the low vertex.
If the low vertex itself is marked, use Lemma~\ref{red:marked-low}.
\end{proof}

\begin{lemma}\label{red:high-flip}
Suppose every separating quadrilateral of a $4$-connected
triangulation has a side containing exactly one vertex.  Every edge
whose ends are high can be flipped while preserving $4$-connectivity.
\end{lemma}

\begin{proof}
Let \(ac\) be such an edge, with facial apices \(b,d\).  They are
nonadjacent.  Suppose they have a common neighbour \(x\) other than
\(a,c\).  If \(ax\) is an edge, the facial triangles
\(abc,acd,adx,axb\) close the link of \(a\), making it low.
Thus \(ax\) is absent, and \(badxb\) is an induced quadrilateral
with \(c\) strictly on one side.  Both sides are nonempty.
If the \(c\)-side is a singleton, \(c\) is low.  Otherwise the
opposite side is a singleton \(w\), and the faces \(abw,adw\)
together with \(abc,acd\) again make \(a\) low.  Both conclusions
are impossible.  Hence the only common neighbours of \(b,d\) are
\(a,c\), and replacing \(ac\) by \(bd\) creates only the two intended
facial triangles.  The resulting triangulation is $4$-connected.
\end{proof}

\begin{proposition}\label{red:structure}
Choose a $4$-connected triangulation \(G\), a quartet \(M\), and an
unrealized order of \(M\), with \(|V(G)|\) minimum over all such
choices.  Then the following hold.
\begin{enumerate}
\item \(M\) is independent and every vertex of \(M\) has degree at
least six;
\item every separating quadrilateral has a side containing exactly
one vertex; equivalently, every $4$-cut has a singleton component;
\item the low vertices are independent and unmarked, and each has
at most one marked neighbour;
\item every edge joining two high vertices can be flipped while
preserving $4$-connectivity.
\end{enumerate}
\end{proposition}

\begin{proof}
The marks are independent by Lemma~\ref{red:marked-edge}, and none
is low by Lemma~\ref{red:marked-low}.

Suppose a separating quadrilateral has at least two strict vertices
on each side.  It is induced, since a diagonal would cut off an empty
$2$-face side.  If the marks split strictly two on each side, use
Lemma~\ref{red:quad-orders}.  Otherwise some closed side has at most
one strict mark.  Replace its strict interior by a new vertex adjacent
to all four corners, marking that vertex precisely when a mark was
removed.  The result is a smaller $4$-connected triangulation.
All new triangles are facial and every retained triangle remains
facial.  Minimality supplies a cycle in the required order.  Expand
its turn at the new vertex by Lemma~\ref{classical:quad-path}.
The expansion inserts exactly the discarded strict vertices and
preserves the order, a contradiction.  The equivalent assertion
about $4$-cuts follows from Lemma~\ref{classical:fourcut}.

If two low vertices are adjacent, contract their edge.  The
octahedron is already excluded by Lemma~\ref{red:marked-low}.
Thus Lemma~\ref{classical:low-contract} gives a smaller
$4$-connected triangulation, and every cycle in it lifts through
the two lows.  Neither low is marked, so minimality again gives a
contradiction.  Each low has at most one marked neighbour by the
last assertion of Lemma~\ref{red:quad-orders}.  Part (4) is
Lemma~\ref{red:high-flip}.

It remains to exclude a marked vertex \(A\) of degree $5$.
Its link contains a high vertex \(c\), since the lows are independent.
Write the link as \(p,c,q,r,s\), and flip \(Ac\) to \(pq\).
The resulting triangulation is $4$-connected and \(A\) has degree
$4$.  The other marks remain interior to its complementary
quadrilateral disk.  Apply the last assertion of
Lemma~\ref{red:marked-low} with endpoint pairs
\((p,q),(r,s)\) and connectors \(qr,sp\).  Its cycles avoid \(pq\),
the only edge absent from \(G\), and therefore realize all orders
already in \(G\).  This contradiction proves (1).
\end{proof}

\section{Pentagonal disks}\label{pent:section}

In this section \(T\) is a near-triangulation with induced outer
pentagon \(C\), with no separating triangle, such that every induced
quadrilateral has at most one vertex in its bounded interior.
We first adapt the pentagonal argument of
Liu, Wang and Yu~\cite[Section~5]{LiuWangYu2026} to obtain a single spanning path.
Unlike their theorem for two paths, this form requires no subgraph of minimum degree $4$.

\begin{lemma}\label{pent:local}
Suppose \(T-C\) has at least three vertices, and put
\(Z=\{v\in V(C):d_T(v)=3\}\).  Then the following hold.
\begin{enumerate}
\item if the two neighbours of \(v\) on \(C\) have a common interior
neighbour, then \(v\in Z\);
\item no interior vertex has four neighbours on \(C\);
\item \(Z\) is independent, and deleting \(v\in Z\) replaces \(v\)
on the outer pentagon by its unique interior neighbour.
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(a,b\) be the boundary neighbours of \(v\), and let \(w\) be
their common interior neighbour.  If \(vw\) is an edge, the facial
triangles \(avw,bvw\) fill the interior sector at \(v\).
Otherwise \(avbwa\) is induced and encloses exactly one vertex;
its two faces at \(v\) have the same effect.  This proves (1).

An interior vertex adjacent to all five corners makes \(T\) a
$5$-wheel.  If it has exactly four boundary neighbours, its facial
triangles leave an induced quadrilateral enclosing every other
interior vertex, contradicting the hypothesis.  This proves (2).
Two adjacent vertices of \(Z\) would have the same interior apex,
which would have four boundary neighbours.  Finally, the replacement
boundary in (3) is induced, since any additional boundary contact of
the exposed neighbour would again give four boundary neighbours.
\end{proof}

\begin{lemma}\label{pent:endpoints}
For distinct \(x,y\in V(C)\), the graph
\[
 T-\bigl(V(C)\setminus\{x,y\}\bigr)
\]
has a Hamilton \(x\)--\(y\) path if and only if the three deleted
corners have no common interior neighbour of degree $4$ in \(T\).
The bad endpoint pairs form a matching of at most two edges of \(C\).
\end{lemma}

\begin{proof}
A degree-$4$ vertex adjacent to all three deleted corners has
degree at most $1$ in the remaining graph, proving necessity.
The induced outer pentagon has a nonempty interior.
If \(T-C\) has one vertex, \(T\) is a $5$-wheel and every pair is
good.  If it has two vertices \(u,v\), they are adjacent. Each
bounded triangle contains an interior vertex, and adjacent bounded
faces share one.  Euler's formula gives
\(d_T(u)+d_T(v)=9\), so their degrees are four and five.
The degree-$4$ vertex sees three consecutive corners.  The paths
\(xuvy\) and \(xvuy\) show that exactly the complementary rim edge
is bad.

Suppose now that \(T\) is a smallest counterexample to sufficiency,
and put \(Z=\{v\in V(C):d_T(v)=3\}\).  We claim that
\[
 Z\cap\bigl(N_T[x]\cup N_T[y]\bigr)=\varnothing.
\]
Otherwise, by interchanging \(x,y\), choose
\(v\in Z\cap N_T[x]\), with \(v\ne y\), and let \(w\) be its
interior neighbour.  The disk \(T-v\) has an induced outer pentagon
and inherits all the hypotheses.  All its interior degrees are
unchanged.  Since \(xw\) is an edge, a spanning \(w\)--\(y\) path
after deleting its other three corners extends to the required
\(x\)--\(y\) path in \(T\).  This is also true when \(v\ne x\),
because the smaller path then omits \(x\).
Minimality therefore supplies a degree-$4$ common neighbour of
the three corners \(V(C)\setminus\{v,y\}\).  Its degree is unchanged
in \(T\).  If \(v=x\), this is the excluded obstruction.
Otherwise these three neighbours are consecutive on \(C\), as
they lie in the induced $4$-cycle link of a degree-$4$ interior
vertex.  Thus \(x,v,y\) is a boundary subpath.  The middle corner
of the complementary triple is in \(Z\), by
Lemma~\ref{pent:local}(1).  Repeating the argument with \(x,y\)
interchanged puts the adjacent middle corner of the other
complementary triple in \(Z\), contradicting
Lemma~\ref{pent:local}(3).  This proves the claim.

Let \(R\) be the shorter \(x\)--\(y\) arc of \(C\), and write the
other arc as \(x,u_1,\ldots,u_j,y\), where \(j\in\{2,3\}\).
The interior neighbours of each \(u_i\), in facial order, form a
nonempty induced path \(P_i\).  Consecutive paths meet exactly in
the interior apex of \(u_iu_{i+1}\).  If \(j=3\) and
\(w\in V(P_1)\cap V(P_3)\) is not adjacent to \(u_2\), the
quadrilateral \(u_1u_2u_3wu_1\) encloses a singleton of degree
$4$ adjacent to the three deleted corners, a contradiction.
If \(w\) is adjacent to \(u_2\), the two facial triangles imply
\(P_2=\{w\}\).  This is the only possible nonconsecutive meeting.
Consequently
\[
 X=xP_1\cdots P_jy
\]
is a path after common ends are identified, and
\(J=T-\{u_1,\ldots,u_j\}\) is a near-triangulation with outer
cycle \(R\cup X\).

The first and last pieces of \(X\), extended to \(x,y\), are
induced, since a boundary edge has only one interior facial apex.
No boundary chord of \(J\) meets \(R\).  Such a chord would give
nonconsecutive corners of \(C\) a common interior neighbour; the
intervening corner would belong to \(Z\) by
Lemma~\ref{pent:local}(1), and is equal or adjacent to \(x\) or
\(y\), contrary to the claim.

For each boundary chord \(ab\) of \(J\), consider the disk bounded
by \(ab\cup aXb\), and retain the inclusion-maximal such disks.
Their interiors, and the interiors of their intervals on \(X\),
are disjoint.  Each interval contains strictly inside it a junction
of two successive induced pieces of \(X\); hence there are at most
\(j-1\) retained disks.  Replace each by its chord.  The remaining
disk has induced outer boundary of length at least four.  Indeed,
it contains \(R\) and the first and last neighbours of \(x,y\)
on \(X\).  These two neighbours survive because no chord meets
\(R\), and they are distinct by Lemma~\ref{pent:local}(2).

Prescribe every edge of \(R\) and every retained chord.  There are
at most
\[
 |E(R)|+j-1=3
\]
such edges.  Lemma~\ref{classical:tutte-cycle} supplies an outer
Tutte cycle containing them, and Lemma~\ref{classical:disk} makes
it spanning.  In each retained chord disk, prescribe the gate
\(ab\) and one boundary edge incident with each internal junction
of its induced boundary pieces.  There are at most two junctions.
Again Lemma~\ref{classical:tutte-cycle} gives a cycle containing
the gate and every junction.  Lemma~\ref{classical:disk} forces
all the induced boundary pieces onto it and makes it spanning.
For a triangular chord disk the assertion is immediate, since
the triangle is facial.  Delete \(ab\) from this cycle and
substitute the resulting spanning path for \(ab\) in the main
cycle.  The disjointness of the chord disks makes the result a
Hamilton cycle of \(J\).  Deleting \(E(R)\) and the internal
vertices of \(R\) gives the required path, a contradiction.

Finally, the three boundary neighbours of any obstructing
degree-$4$ vertex are consecutive, so a bad pair is an edge of
\(C\).  When there are at least three interior vertices, the middle
corner of each such triple belongs to the independent set \(Z\).
Thus there are at most two bad pairs, and if there are two their
edges are disjoint.  The two small cases were checked above.
\end{proof}

Add a vertex \(k\) outside \(C\), adjacent to all five corners, and
denote the resulting $4$-connected triangulation by \(K\).  A
\emph{turn} at \(k\) is the unordered pair of its neighbours on a
cycle.  An edge of \(C\) forbids the turn consisting of its two ends.

\begin{lemma}\label{pent:spoke}
If \(v\in V(C)\) has degree at least $5$ in \(K\), then the spoke
\(kv\) can be flipped while preserving $4$-connectivity.
\end{lemma}

\begin{proof}
Let \(a,b\) be the neighbours of \(v\) on \(C\).  Any further
common neighbour \(x\) of \(a,b\), other than \(k,v\), is interior
to \(T\).  If \(vx\) is an edge, the facial triangles \(avx,bvx\)
make \(x\) the sole interior neighbour of \(v\), giving
\(d_K(v)=4\).  If \(vx\) is absent, the induced quadrilateral
\(avbxa\) encloses exactly one vertex, whose two faces at \(v\)
give the same contradiction.  Thus \(a,b\) have no further common
neighbour, and flipping \(kv\) to \(ab\) creates no separating
triangle.
\end{proof}

\begin{lemma}\label{pent:cap}
Let \(m_1,m_2,m_3\) be independent vertices of \(T\), at most one
of them on \(C\), and suppose each interior mark has degree at
least five in \(T\).  For every matching \(F\subseteq E(C)\) and
every order of \(k,m_1,m_2,m_3\), \(K\) has a Hamilton cycle in
that order whose turn at \(k\) is not an edge of \(F\).
\end{lemma}

\begin{proof}
There are at least three interior vertices.  This is immediate if
all marks are interior; otherwise the two interior marks both have
degree at least $5$, excluding the $2$-interior-vertex case of
Lemma~\ref{pent:endpoints}.  We induct on the number of interior
vertices.

First consider any legal flip \(kv\) to \(ab\), writing the original
rim as \(a,v,b,c,d,a\).  Delete \(k\) after the flip, and apply
Theorem~\ref{thm:main} with growing pair \((a,b)\) and opposite
pair \((c,d)\).  The first movable vertex is \(v\). A $1$-vertex
prefix gives an \(a\)--\(b\) path through a common neighbour,
and \(v\) is the unique such neighbour after \(k\) is deleted.
Every positive prefix path avoids the added endpoint edge \(ab\).

If there is no mark at \(a,b\), choose the first prefixes with one
and two marks.  Both are positive.  Their singleton marks differ,
so the $2$-insertion observation, with connectors \(bc,da\),
gives all orders using only original edges.  If the boundary mark
is \(a\) or \(b\), then \(v\) is unmarked.  The first positive
prefix has just that boundary mark, and a later prefix has two
marks.  Again the singleton marks differ and both growing paths
avoid \(ab\).  These alternatives also cover \(v\) being the
boundary mark, since it then becomes an interior vertex of the
quadrilateral.

Write \(C=v_0v_1v_2v_3v_4v_0\) and \(e_i=v_iv_{i+1}\), with
subscripts modulo five.  Flipping \(kv_i\) gives connectors
\(e_{i+1},e_{i+3}\).  If there is no unmarked low vertex on \(C\),
at most its single boundary mark is low.  There are at least two
different connector matchings disjoint from \(F\). Extend \(F\)
to a $2$-edge matching, and rotate it to \(\{e_0,e_2\}\); then
\(\{e_1,e_3\}\) and \(\{e_1,e_4\}\) are both available.
At most one corresponding spoke is at the possibly low mark.
The other is high, so Lemma~\ref{pent:spoke} and the preceding
construction prove the assertion.

Otherwise choose an unmarked low \(v\in V(C)\), and write
\[
 N_K(v)=\{k,a,z,b\},
\]
where \(z\) is its sole interior neighbour.  Suppose first that
\(d_T(z)\geq5\).  Delete \(v\) and add \(ab\).
This suppression preserves $4$-connectivity.  Indeed, a further
common neighbour \(x\) of \(a,b\), other than \(k,v,z\), is interior
to \(T\) and nonadjacent to \(v\).  The induced quadrilateral
\(avbxa\) encloses \(z\), hence has \(z\) as its unique interior
vertex.  Its four faces give \(N_T(z)=\{a,v,b,x\}\), a contradiction.

Delete \(k\) in the suppressed graph and apply
Theorem~\ref{thm:main} with pairs \((a,b),(c,d)\).
The first movable vertex is now \(z\).  If the boundary mark is
\(a\) or \(b\), it is adjacent to \(z\), so independence makes
\(z\) unmarked.  Thus the first positive prefix again has one
mark, and the later $2$-mark prefix supplies a different singleton.
If the boundary mark is elsewhere, or absent, the ordinary
$1$-mark and $2$-mark prefixes are positive.  The resulting
cycles avoid \(ab\).  Insert \(k\) into \(bc\) or \(da\), and
restore \(v\) by replacing \(kb\) with \(kvb\), or \(ka\) with
\(kva\), respectively.  The cap turn is then \(\{v,c\}\) or
\(\{v,d\}\).  Both are nonedges of the original rim, so avoid
\(F\).  Only the unmarked vertex \(v\) was inserted.

It remains that \(d_T(z)=4\).  Write
\[
 N_K(z)=\{v,a,x,b\}.
\]
Both \(v,z\) are unmarked, and \(x\) is interior by
Lemma~\ref{pent:local}(2).  Contract \(vz\) to \(v'\).
Lemma~\ref{classical:low-contract} gives a $4$-connected
triangulation \(K'\); its order excludes the octahedral exception.
The disk \(T'=K'-k\) has the induced outer pentagon obtained by
replacing \(v\) with \(v'\), and \(N_{T'}(v')=\{a,x,b\}\).
Every remaining interior degree is unchanged, and the three marks
remain independent with the same boundary status.

We check the small-quadrilateral hypothesis.  An induced
quadrilateral avoiding \(v'\) uses unchanged vertices and edges.
Its bounded side contains neither the old boundary vertex \(v\)
nor \(z\), since the edge \(vz\) keeps them on the same side.
An induced quadrilateral through \(v'\) must use \(a,b\) as its
neighbours there. The other choices have chords \(ax\) or \(bx\).
Write it as \(v'aybv'\).  Here \(y\ne x\), and
\(zaybz\) is an induced quadrilateral of \(T\) with the same
bounded interior; the contracted edge \(vz\) is on its exterior
side.  Thus every such quadrilateral still encloses at most one
vertex.

Transport \(F\) by the five boundary positions and apply induction
to \(T'\).  The turn of the resulting cycle at \(v'\) lifts through
the path \(vz\). \(k,x\) are exclusive neighbours of \(v,z\),
respectively, and \(a,b\) are shared, so its two incidences can
always be assigned to different ends.  If \(kv'\) is used, it
becomes \(kv\).  Hence the cap's boundary positions, the forbidden
turn condition and the marked order are all preserved.
\end{proof}

\begin{lemma}\label{pent:separator}
Let \(G\) be a $4$-connected triangulation in which every separating
quadrilateral has a singleton side and the low vertices are independent.
Let its four marks be independent and have degree at least $6$.
Suppose an induced separating pentagon \(P\) contains at most two
marks, both strict sides contain marks, and one strict side contains
exactly one mark.  Then every order is realized.
\end{lemma}

\begin{proof}
Let \(t\) be the sole mark on one strict side, retain the opposite
closed disk \(T\), and cap its outside by \(k\).  Both \(P\)-disks
satisfy the hypotheses of this section.  To verify the
quadrilateral condition, take an induced quadrilateral \(S\) in
either disk.  A strict mark on the opposite side of \(P\) is
outside \(S\) and, having degree at least $5$, has a neighbour
outside its four vertices.  Their edge cannot cross \(S\).
Thus the exterior of \(S\) contains at least two vertices, forcing
its bounded interior to contain at most one.

Let \(F\) be the bad endpoint pairs of the discarded disk.
By Lemma~\ref{pent:endpoints}, \(F\) is a matching of at most two
rim edges.  If at most one mark is on \(P\), apply
Lemma~\ref{pent:cap} to \(T\), marking \(k\) in place of \(t\).
All interior marked degrees are unchanged.  Its cap turn avoids
\(F\) and therefore expands to a spanning endpoint path through
the discarded strict interior.  This proves the assertion in
these cases.

Suppose now that \(B,C\) are marked corners and \(M\) is the
strict mark of \(T\).  We first choose a high spoke with both
connectors outside \(F\).  Use the notation \(v_i,e_i\) of the
preceding proof.  If \(e_j\in F\), its obstruction is an original
low vertex \(r\) adjacent to \(v_{j+2},v_{j+3},v_{j+4}\).
At the middle corner \(v=v_{j+3}\), the two facial triangles
make \(r\) the only strict neighbour on the discarded side.
Consequently \(d_G(v)=d_K(v)\).  Since \(v\) is adjacent to the
low \(r\), low independence makes \(v\) high.  The spoke at \(v\)
has connectors \(e_{j+4},e_{j+1}\).  They avoid \(e_j\) and also
any second edge of \(F\), which must be \(e_{j+2}\) or \(e_{j+3}\).
If \(F\) is empty, let \(r_T=|V(T)\setminus V(P)|\).  The mark \(M\) has at
most three rim neighbours, whence
\[
 6\leq d_G(M)=d_T(M)\leq r_T+2.
\]
Thus \(r_T\geq4\), and Lemma~\ref{pent:local}(3) leaves a high
rim vertex.  In either case Lemma~\ref{pent:spoke} gives a legal
high spoke \(kv\) with two good connectors.

Write the rim \(a,v,b,c,d,a\), flip \(kv\) to \(ab\), delete
\(k\), and apply Theorem~\ref{thm:main} with growing pair
\((a,b)\).  The first movable vertex is \(v\).  There are three
possible placements of \(B,C\).

If \(v\) is one of them, the other is on \(\{c,d\}\), by
independence.  The first prefix contains the mark \(v\), and a
later prefix acquires \(M\).  The singleton marks at these cuts
are \(v\) and the other boundary mark.  If \(v\) is unmarked and
exactly one boundary mark is in \(\{a,b\}\), the first positive
prefix has that singleton mark; after \(M\) enters, the other
boundary mark is the singleton on the opposite path.  In both
cases, the $2$-insertion observation gives all orders with good
turns, and the positive growing paths avoid \(ab\).

Finally suppose \(\{B,C\}=\{a,b\}\).  The first positive path is
\(BvC\), and the other path contains \(M\).  Inserting \(k\) into
the two good connectors gives the two orders in which \(k\) is
adjacent to \(M\).  For the remaining order use the empty prefix.
Join its artificial edge \(BC\) to the complementary spanning
path by the original connectors, then replace \(BC\) with
\(BkC\).  This removes the artificial edge and gives a turn
nonfacial on the original pentagon, hence outside \(F\), with
\(k\) opposite \(M\).  There is no other placement, since both
boundary marks cannot lie on the edge \(cd\).

In all cases expand the good cap turn by
Lemma~\ref{pent:endpoints}.  The replacement contains \(t\) and
all discarded strict vertices, and omits the other three corners.
A marked corner is used once as an endpoint, or retains its
previous position on the cycle.  Thus the expansion realizes
the prescribed order in \(G\).
\end{proof}

\section{A common cell outside a marked neighbourhood}\label{cell:section}

\begin{lemma}\label{cell:deletion}
Let \(G\) be a $4$-connected triangulation in which every separating
quadrilateral has a singleton side.  For any \(A\in V(G)\), the
graph \(H=G-N[A]\) is connected whenever it is nonempty.  If
\(|V(H)|\geq3\), then its inherited embedding, with \(A\) in the
outer face, is a $2$-connected near-triangulation.
\end{lemma}

\begin{proof}
The link \(C=G[N(A)]\) is induced.  Regard \(G-A\) as a disk with
outer cycle \(C\).  Every bounded triangular face contains a
vertex of \(H\), and any two such faces adjacent across an interior
edge have a common vertex in \(H\). An edge with both ends on
\(C\) is a boundary edge.  The adjacency graph of the bounded
faces is connected.  All their \(H\)-vertices therefore belong
to one component, proving connectivity.

Suppose \(x\) is a cutvertex of \(H\).  Every maximal nonempty
interval of \(H-x\) vertices in the cyclic link of \(x\) belongs
to one component of \(H-x\).  Choose an interval from one component,
bounded by vertices \(s,t\in V(C)\), with another component
represented on the other link arc.  Both arcs contain vertices
of \(H-x\), so \(s,t\) are distinct and nonadjacent, since the
link is induced.  Also \(Ax\notin E(G)\).  Thus \(AsxtA\) is
an induced quadrilateral with an \(H\)-vertex on each side.
Its singleton side consists of a vertex \(v\in V(H)\).
Triangulation forces \(v\) to be adjacent to all four corners,
including \(A\), a contradiction.

Finally \(N[A]\) is connected, so all deleted vertices belong
to one face of the inherited embedding of \(H\).  Every other
face is an original triangle.  $2$-connectivity makes its outer
facial walk a cycle.
\end{proof}

Fix henceforth the minimum counterexample of
Proposition~\ref{red:structure} and a mark \(A\).  Put
\(C=G[N(A)]\) and \(H=G-N[A]\).  The other three marks belong to
\(H\), so Lemma~\ref{cell:deletion} applies.  A boundary vertex
\(q\) of \(H\) has a nonempty \emph{contact set}
\[
 \Gamma(q)=N_G(q)\cap V(C).
\]
Indeed, an outer edge incident with \(q\) has an original facial
apex in \(C\).

\begin{lemma}\label{cell:contacts}
For every boundary vertex \(q\) of \(H\), its contact set is one
of the following types.
\begin{enumerate}
\item a single high vertex;
\item two consecutive high vertices of \(C\);
\item three consecutive vertices \(a,\ell,b\) of \(C\), where
\(\ell\) is low and \(N_G(\ell)=\{A,a,q,b\}\).
\end{enumerate}
\end{lemma}

\begin{proof}
If \(u,v\in\Gamma(q)\) are nonadjacent on \(C\), then
\(AuqvA\) is induced.  Both its sides contain vertices of \(C\).
One side is a singleton, so one of the two \(u\)--\(v\) arcs
of \(C\) has exactly two edges.  Write that arc as \(u\ell v\).
Since \(|C|\geq6\), the other arc contains at least three internal
vertices.  Hence the short side is precisely \(\{\ell\}\), and
\[
 N_G(\ell)=\{A,u,q,v\}.
\]
In particular \(\ell\in\Gamma(q)\) and is low.

Any four vertices of a cycle of length at least six contain two
whose two connecting arcs both have at least three edges.
Thus \(|\Gamma(q)|\leq3\).  For three contacts, choose two that
are nonadjacent on \(C\).  The preceding paragraph forces their
intervening low vertex to be a contact, which must be the third.
Thus the triple is consecutive and its centre is low.
Two contacts must be consecutive,
since otherwise a third was just forced.

If a low vertex of \(C\) is a contact of \(q\), its induced
$4$-cycle link contains \(A,q\) as opposite vertices, with its
two neighbours on \(C\) between them.  Both those neighbours
are contacts of \(q\).  Thus the single and double contact sets
contain only high vertices.
\end{proof}

Dissect the closed outer disk of \(H\) by all its boundary chords.
The resulting regions, with their enclosed vertices and edges, are
called \emph{filled boundary cells}.  Their weak dual is a tree.
A boundary vertex belongs to each incident closed cell.

\begin{lemma}\label{cell:common}
Some filled boundary cell \(K\) of \(H\) contains all three other
marks in its closed disk.  Its boundary is an induced cycle of
length at least four, its strict interior is nonempty and connected,
and every boundary vertex has a neighbour in its strict interior.
\end{lemma}

\begin{proof}
We first show that no boundary chord \(xy\) of \(H\) separates two
marks strictly.  Both facial apices of \(xy\) belong to \(H\),
so \(\Gamma(x)\) and \(\Gamma(y)\) are disjoint.  For
\(p\in\Gamma(x)\), \(q\in\Gamma(y)\), the simple cycle
\(ApxyqA\) has no possible chord except \(pq\).  Its path
\(xpAqy\) lies outside \(H\) except at its ends, so it separates
the two strict \(H\)-sides of \(xy\).

If some \(p,q\) are nonadjacent, this is an induced pentagon.
It contains \(A\) and at most one other mark, since \(xy\) is
an edge and the marks are independent.  Two strict marked sides
therefore give either a $2$--$1$ split with one boundary
mark, or a $1$--$1$ split with two boundary marks.
Lemma~\ref{pent:separator} resolves every order, a contradiction.

Otherwise choose adjacent contacts \(p\in\Gamma(x)\) and
\(q\in\Gamma(y)\).  Disjointness of the contact sets excludes
\(xq,yp\).  Removing the facial triangle \(Apq\) from the
pentagon leaves the induced quadrilateral \(pxyqp\), still
separating the two strict marks.  Neither side can be a singleton, since a
singleton marked vertex would have degree $4$.  This contradicts
Proposition~\ref{red:structure}.

For each remaining mark \(m\), the cells whose closures contain
\(m\) form a connected subtree of the weak dual. It is a singleton if
\(m\) is interior to \(H\), and the path of incident cells if it
is on the outer boundary.  If two such subtrees were disjoint,
a dual edge between them would give a boundary chord placing
the corresponding marks strictly on opposite sides.  This has
just been excluded.  The three subtrees pairwise intersect, and
the Helly property for subtrees of a tree gives a common cell \(K\).
For completeness, the median of vertices chosen from their
three pairwise intersections belongs to all three subtrees.

The cell boundary is induced by construction.  An empty cell
is triangular, so cannot contain three independent marks.
A triangular cell with nonempty interior would be a separating
triangle, since \(A\) is outside it.  Thus its rim has length
at least four and its interior is nonempty.  The bounded-face
adjacency argument in Lemma~\ref{cell:deletion} makes that
interior connected.  A rim vertex without an interior neighbour
would force an edge between its two rim neighbours, contradicting
the induced boundary.
\end{proof}

\begin{lemma}\label{cell:triple}
For the cell \(K\) in Lemma~\ref{cell:common}, some rim vertex
\(q\) has at most two contacts on \(C\).  Consequently \(C\)
can be oriented and labelled
\[
 B,C_1,\ldots,C_m,D,E,F,B,\qquad m=d_G(A)-4\geq2,
\]
so that \(C_1\) is high and
\(\Gamma(q)=\{C_1\}\) or \(\Gamma(q)=\{B,C_1\}\).
\end{lemma}

\begin{proof}
Suppose every vertex \(q_i\) of the rim
\(q_1\ldots q_kq_1\) has three contacts.  By
Lemma~\ref{cell:contacts}, write them in cyclic order as
\((a_i,\ell_i,b_i)\), with
\[
 N_G(\ell_i)=\{A,a_i,q_i,b_i\}.
\]
The \(\ell_i\) are distinct and occur in the same cyclic order
as the \(q_i\). The edges \(\ell_iq_i\) are disjoint crosscuts
of the annulus between \(C\) and the rim of \(K\).
Consecutive low centres have distance at least two on \(C\),
by low independence.  Also no \(q_i\) is marked, since its
neighbour \(\ell_i\) already has the marked neighbour \(A\).
Thus the other three marks lie strictly inside \(K\), and \(k\geq4\).

The two radial paths \(Aa_iq_i\) and \(Ab_iq_i\) bound the
singleton-low wedge containing \(\ell_i\).  These wedges have
disjoint interiors.  Between consecutive wedges the edge
\(q_iq_{i+1}\) bounds the sector with boundary walk
\[
 A b_i q_i q_{i+1} a_{i+1} A.
\]
The wedges and these sectors cover the entire exterior of \(K\),
including vertices in other filled cells of \(H\).  We construct
in each sector a path \(R_i\) from \(b_i\) to \(a_{i+1}\)
covering its strict vertices and omitting \(A,q_i,q_{i+1}\).
Indices are cyclic.

If the distance from \(\ell_i\) to \(\ell_{i+1}\) on \(C\)
is two, then \(b_i=a_{i+1}=h\).  The actual sector is the facial
triangle \(q_ihq_{i+1}\), and \(R_i\) is the $1$-vertex path \(h\).
If the distance is three, \(b_i a_{i+1}\) is an edge of \(C\).
Remove the facial triangle \(Ab_ia_{i+1}\).  What remains is
an induced quadrilateral
\[
 b_iq_iq_{i+1}a_{i+1}b_i.
\]
Its other side contains \(A\) and \(\ell_i\), whereas its bounded
side is nonempty.  The bounded side is therefore a singleton
\(x\), and we take \(R_i=b_i x a_{i+1}\).

If the distance is at least four, the sector is an induced
pentagon.  Its cross-chords are excluded by the exact contact
triples and the induced cycle \(C\).  Each induced quadrilateral
in this disk encloses at most one vertex. A strict mark of \(K\)
lies on the opposite side and, having degree at least $5$,
has a neighbour outside the four corners, so that opposite
side is not a singleton.  Apply Lemma~\ref{pent:endpoints} with
ends \(b_i,a_{i+1}\).  An obstruction would be a low vertex
adjacent to \(A,q_i,q_{i+1}\), hence a common \(C\)-contact of
\(q_i,q_{i+1}\).  Their exact triples are disjoint at this
distance.  Thus there is no obstruction, and the required
path \(R_i\) exists.

Join the paths \(R_i\) by the low passages \(a_i\ell_i b_i\).
Their interiors are disjoint by the sector decomposition.
They form a simple cycle \(C^*\) whose vertex set is
\[
 V(G)\setminus\bigl(V(K)\cup\{A\}\bigr).
\]
The only shared endpoints occur in distance-two sectors,
where the common high vertex is counted once.
For distinct \(q_i,q_j\), delete the two edges
\(a_i\ell_i,a_j\ell_j\) of \(C^*\).  The resulting paths have
endpoint pairs \((\ell_i,a_j)\) and \((\ell_j,a_i)\).
Joining them by \(\ell_i A\ell_j\), then appending
\(q_ia_i\) and \(a_jq_j\), gives a path whose vertex set is exactly
\[
 \{q_i,q_j\}\cup\bigl(V(G)\setminus V(K)\bigr).
\]
It contains every strict exterior vertex once and has \(A\)
as its only mark.

Replace the strict exterior of \(K\) by a new vertex adjacent
to all its rim vertices, marking it in place of \(A\).
This is a smaller $4$-connected triangulation.  Its only new
triangles are the facial triangles at the cap, since the rim
is induced; every retained triangle remains facial.  It is
strictly smaller because the former exterior contains \(A\)
and the distinct low centres \(\ell_i\).
Minimality supplies a Hamilton cycle in the required order.
Whatever pair \(q_i,q_j\) forms its cap turn, replace that turn
by the exterior path just constructed.  The other rim vertices
retain their positions, and \(A\) takes the cap's marked
position.  This realizes the forbidden order in \(G\), a
contradiction.

There is therefore a rim vertex with a single high contact or
two consecutive high contacts.  In the first case put that
contact at \(C_1\) and its predecessor at \(B\); in the second
put the contacts at \(B,C_1\).  Orient and complete the
labelling of \(C\) as stated.
\end{proof}

\section{A source fan avoiding the marked cell}\label{app:fansection}

Let $G$ be a minimum counterexample to Theorem~\ref{thm:ordered}, and
let $A$ be one of its four marked vertices. We use
Proposition~\ref{red:structure}. In particular, the marks are independent and have degree
at least $6$, every separating quadrilateral has a singleton side,
and the vertices of degree $4$ are independent, unmarked, and have
at most one marked neighbour. Call a vertex \emph{low} if its degree
in $G$ is $4$, and \emph{high} otherwise. These terms always refer
to $G$, before any modification.

Write $C=G[N_G(A)]$ and $H=G-N_G[A]$. Lemma~\ref{cell:common}
gives a filled boundary cell $K$ of $H$ whose closed disk contains
the other three marks. Its rim is induced, its strict interior is
nonempty and connected, and every rim vertex has an interior
neighbour. Marks on the rim of $K$ must also be protected.

By Lemmas~\ref{cell:contacts} and \ref{cell:triple}, some rim vertex $q$ of $K$ has a
contact set of size one or two. Orient and label $C$ as
\begin{equation}\label{app:link}
 B,C_1,\ldots,C_m,D,E,F,B,\qquad m=\deg_G(A)-4\ge2,
\end{equation}
so that its contact set is $\{C_1\}$ or $\{B,C_1\}$. In either
case $C_1$ is high. Put $C_{m+1}=D$ and perform the flips
\begin{equation}\label{app:flips}
 AC_i\longmapsto BC_{i+1}\qquad(1\le i\le m).
\end{equation}
No vertex is suppressed; in particular, low fan vertices are
retained. Denote the resulting graph by $G'$. Delete $A$ and add
ears $\alpha,\beta$ behind $BD,EF$, respectively. The resulting
$2$-ear instance $\mathcal F$ has labels
\begin{equation}\label{app:earlabels}
 (a_0,\alpha,a_1,b_1,\beta,b_0)=(B,\alpha,D,E,\beta,F).
\end{equation}
The only edges of $G'-A$ absent from $G$ are
$BC_2,\ldots,BC_m,BD$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\textwidth]{figures/source_fan.pdf}
\caption{The source fan for $m=4$. Dashed edges in (b) are
added by the flips. The target edge $EF$ and the connecting
edges $DE,FB$ are original edges.}
\label{fig:sourcefan}
\end{figure}

\begin{lemma}\label{app:phase}
The flips in \eqref{app:flips} preserve $4$-connectivity. Run
\textnormal{Sweep} in \eqref{app:earlabels}, stopping immediately
after $C_1$ is output. The subsequence of fan vertices is
$C_m,\ldots,C_1$. All other preceding outputs belong to complete
right pockets of these fan pins, except that a high fan pin may
have its low predecessor as a singleton left pocket. Every other
nonempty left pocket contains the whole remaining fan and passes
it to a left call with fixed first source $B$.

Every whole pocket boundary in this description uses only vertices
of $C$ and outer vertices of the original graph $H$. Its edges
with both ends in $H$ belong to $\BG(H)$. Thus these boundaries
avoid the strict interior of every filled boundary cell of $H$.
\end{lemma}
\begin{proof}
The only original common neighbours of $B,C_2$ are $A,C_1$.
Another one, say $X$, would give the induced quadrilateral
$ABXC_2A$, with high $C_1$ on one side and $D,E,F$ on the other.
Neither side could be a singleton. For $3\le j\le m+1$, an
additional original common neighbour of $B,C_j$ would give a
quadrilateral with at least two link vertices on each side.
For $m=2$, $j=m+1$, these open arcs are $\{C_1,C_2\}$ and
$\{E,F\}$. At the $i$th flip the current common neighbours of
$B,C_{i+1}$ are therefore exactly $A,C_i$. Earlier spokes give
no other common neighbour because the original link is induced.
Every new triangle is facial, so $4$-connectivity is preserved.

We repeatedly use the following consequence. If an $H$-vertex $X$
is adjacent to $C_k,C_r$ with $r-k\ge2$, then $AC_kXC_rA$ is
induced. In our phase applications its opposite side contains
$B,E,F$. Thus $r-k=2$, and its short side is the singleton low
$C_{r-1}$, with fourth neighbour $X$. A gap of at least three
is impossible.

Consider a call with sources $B,C_r$ and remaining fan
$C_1,\ldots,C_{r-1}$. The root has $r=m+1$; every further such
call will be left and introduces no auxiliary edge. By
Lemma~\ref{lem:init}, its two lower neighbour chains meet at
the unique inner apex $C_{r-1}$ of $BC_r$. The $B$-chain contains
the remaining fan in increasing order, and every chord joins
the two chains. A chord with earlier fan end $C_k$ must have
as its other end an original $H$-neighbour $X$ of $C_r$.
The preceding argument allows only $k=r-2$ with $C_{r-1}$ low;
the chord is then the gate behind the terminal triangle with
that apex. The apex is free by initialization and uniquely
supports $BC_r$, so it is the first pin. All earlier fan
vertices are free, apart from that possible predecessor.

Suppose the current fan pin $C_i$ is low. Then $i\ge2$, and
its original neighbours are $A,C_{i-1},C_{i+1},X$ for an outer
vertex $X$ of $H$. Its modified neighbours are
$B,C_{i-1},C_{i+1},X$. The first and third are upper, while
$C_{i-1}$ is lower. Also $X$ remains lower, since otherwise
$C_i$ would have degree $1$ in the induced lower disk.
The terminal disk is therefore the facial triangle
$C_iC_{i-1}X$. Deleting the pin has no pocket and exposes
$C_{i-1}X$. The preceding chord description makes $C_{i-1}$
free; it is high by independence of the lows.

If $C_i$ is high, its first upper neighbour is $B$. The
remaining fan precedes it on the lower $B$-chain, and none
belongs to its right pocket or gates. Suppose a left pocket
has old gate end $C_j$ and new end $b_L$. The new end is an
original $H$-neighbour of $C_i$. For $j\le i-2$, the original
induced quadrilateral $AC_jb_LC_iA$ forces $j=i-2$ and makes
the entire pocket the singleton low $C_{i-1}$. The case
$j=i-1$ is not a chord, since $C_{i-1}C_ib_L$ would be facial
and its opposite edge becomes outer on pin deletion. Every
other nonempty extreme left pocket therefore starts before
$C_1$ and contains the entire remaining fan strictly. Its
sources are $B,C_i$, so the initialization applies again.
A partial left pocket cannot be $\{C_1\}$, as $C_1$ is high.

The next-pin assertion requires the full right cleanup.
Formula~\eqref{eq:liftfrontier} retains $cp$ as the first
upper edge when $c=B$, $p=C_i$. That edge remains $BC_i$
throughout the right call. With an empty left pocket,
$C_{i-1}$ is free after cleanup and uniquely supports this
edge. Lemma~\ref{lem:pieces} creates no other lower chord
there. A singleton-low left transfer instead changes the
first edge to $BC_{i-1}$, and its exposed left gate makes
$C_{i-2}$ free and the unique first supporter. In each
case the protected invariant puts that supporter in the
terminal cell. Monotone support order in
Lemma~\ref{lem:strip} excludes any earlier eligible vertex,
so the leftmost rule selects the next fan vertex. If the
whole fan enters a left call, this argument restarts after
the right call finishes. This proves the order and the
description of all preceding outputs.

Initially the lower boundary uses only link vertices and
outer vertices of $H$. An $H$-vertex adjacent to a deleted
link vertex lies on the inherited outer boundary of $H$.
Deleting a fan pin exposes only its original $H$-neighbours
and adjacent link vertices. Singleton-low left transfers
expose no further vertex. Complete cleanup retains old
boundary arcs, gate ends, and the pin's exposed neighbour
interval. A full-fan left call uses actual edges and has
the same neighbour-chain description. These observations
preserve the claimed provenance. In particular, every
$H$--$H$ edge of a whole pocket boundary lies in $\BG(H)$,
regardless of the internal order of its recursive call.
\end{proof}

\begin{lemma}\label{app:guard}
Every vertex of the closed cell $K$ remains unoutput until
after $C_1$ is output.
\end{lemma}
\begin{proof}
The strict vertices of a pocket have no residual neighbour
outside it except its gate ends. Consider a phase pin $C_i$
with $i\ge2$. The old end of its right gate follows $C_i$
on the lower contour, and the new end is adjacent to $C_i$.

If $q$ has contacts $\{B,C_1\}$, maintain that it is a
movable lower $B$-neighbour before the remaining fan, or a
retained target corner of a full-fan left call. This holds
initially. Its position excludes the right pocket and its
old gate, and its nonadjacency to $C_i$ excludes the new
gate. Pocket separation then excludes every edge from a
strict right-pocket vertex to $q$. Right cleanup gives it
no new upper neighbour. Neither earlier fan pins nor
singleton-low left transfers are adjacent to $q$. In a
full-fan left pocket the edge $qC_1$, with $C_1$ strict,
puts $q$ inside or on the gate. Nonadjacency to $C_i$
excludes the new gate end. Thus it remains a movable
$B$-neighbour or becomes the retained old gate end, and
the invariant restarts in the child with first source $B$.

If $q$ has sole contact $C_1$, maintain instead that it
is unexposed in each full-fan call. Initially it is
adjacent to neither source. The vertex $C_1$ lies before
$C_i$, outside its right pocket and gates. The edge
$qC_1$ excludes $q$ from that strict pocket. Its
unexposed state excludes the old gate, and nonadjacency
to $C_i$ excludes the new gate. No strict right-pocket
vertex can therefore meet $q$, so right cleanup keeps
it unexposed. Singleton-low left transfers are also
nonadjacent. In a full-fan left pocket $C_1$ is strict,
so $qC_1$ puts $q$ inside or on its gate. The same two
exclusions eliminate the gate ends. Thus $q$ is strict
in the child and nonadjacent to its sources $B,C_i$,
so remains unexposed after initialization.

The strict interior of $K$ is connected, and every
whole phase-pocket boundary avoids it by
Lemma~\ref{app:phase}. A pocket contains all or none
of this interior. A right pocket cannot contain it.
$q$ is outside the pocket and its gates but has an
interior neighbour. Nor can a rim vertex of $K$ be
strict in the right pocket, since its interior
neighbour remains outside and cannot be a gate end.
Rim vertices that are gate ends are retained.

A singleton left pocket is a link vertex and avoids
$K$. A full-fan left pocket either avoids its
interior, in which case the same argument excludes
all strict vertices of $K$, or contains that entire
interior. In the latter case every rim vertex lies
in the closed child disk, since it has an interior
neighbour; any that is not strict is a retained
gate end. The guard has the state proved above,
so the argument continues in that child. Induction
through the full-fan calls and their complete
right and singleton-left transfers proves the
assertion. We stop after outputting $C_1$, before
processing its pockets.
\end{proof}

\section{Tooth contacts and lifting}\label{app:toothsection}

The \emph{first spine} of a rooted comb is the entire
root-to-first-leaf path, not merely its active spine.
A \emph{genuine tooth} is a component off this first spine,
together with its attachment cell. Its \emph{gate} is the
boundary chord separating that component from the spine;
its \emph{strict set} is the whole far side of the chord,
excluding its ends. A continuation beyond a degree-$2$
active mark need not be genuine. We include such
continuations only where the protected-state induction
explicitly requires them.

\begin{lemma}\label{app:reflected}
At every elementary prefix of \textnormal{Sweep}, the
residual boundary tree is a comb whose first contour
starts on the $b_1$ side of the target ear and proceeds
towards $b_0$. Its teeth lie on the opposite side from
those of the source comb.
\end{lemma}
\begin{proof}
Induct on the movable-set size. At complete-round states
the residual tree is a path by Proposition~\ref{prop:macro}.
Deleting a free pin from its terminal cell leaves the
old rootward path and the two possible nested chord arms
of Lemma~\ref{lem:pieces}. In the stated contour the
first spine continues into the right arm, and a left
arm is a tooth. With at most one arm the tree is a path.
Terminal-triangle deletion also leaves a path.

During a right call, replace the old right arm by the
child residual tree, deleting its temporary target-ear
leaf. This is the lower gluing of
Lemma~\ref{lem:rightlift}, which contracts no residual
cell. The old rootward path followed by the child first
spine is the new first spine; the pending left arm is
a tooth at the attachment. The parent contour enters
the child from $a_R$ towards $b_R$, exactly the child's
first residual contour. All child teeth therefore have
the required placement. If only the child target ear
remains, the old path and left arm form a path.

During a left call the right arm has disappeared. The
old path precedes the child residual comb, again with
its target ear deleted. The contour enters from $b_L$
towards $a_L$, agreeing with the child's orientation.
No new branch occurs on the old path. These cases
exhaust all elementary prefixes.
\end{proof}

A real vertex means a vertex other than a temporary
ear. Call a selected vertex \emph{spinal} if it is
incident with a cell of the full first spine, including
the source-ear cell. We need the following consequences
of the exact lifting formulas for vertices as well as
for boundary trees.

\begin{lemma}\label{app:lifting}
Under a right or left lift the following hold.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item A surviving genuine child tooth is unchanged or
is a terminal sub-tooth of a child tooth. Its strict
set is contained in the old strict set; no old parent
vertex enters that set.
\item A real child vertex that is interior or spinal
remains interior or spinal in the parent prefix.
\item If a surviving genuine tooth is attached at a spinal
cell $Y$, strictly before another spinal cell $W$,
then its attachment remains strictly before the
image of $W$. Every surviving old parent tooth is
before the retained child spine.
\end{enumerate}
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:rightlift}. The
selected neighbours of the child pole $w$ form
$Z=z_0\cdots z_j$, with $z_0=p$, and $r$ is the last
old parent upper contact. For $r=w$ the source spines
concatenate. Otherwise, the exact quotient contracts
an old pendant subtree $X$ and an initial child corner
path $J_0$ to the cell at $cp$. Each old tooth reached
by $X$ is absorbed wholly. The child corner follows
the first spine until its first branching cell and
then follows the right tooth there. A surviving
child tooth is therefore unchanged or is a terminal
part of that tooth.

For strict vertex sets this requires a further check.
A surviving child pole gate $wz_h$ becomes the actual
parent gate $rz_h$. The neighbours of $r$ on $Z$
form a final interval. Once $rz_h$ occurs, monotone
strip order forces every later base vertex to have
$r$ as its only old upper contact. An earlier contact
would reverse strip order, and a later one would
contradict the choice of $r$. The far-side strip is
the same fan over that final base interval, with
pole $w$ replaced by $r$. Its strict selected pocket
vertices are unchanged, or form the terminal subset
behind the first surviving gate if earlier gates
contracted.

No old parent vertex enters this side. The old upper
disk minus $r$ is connected and meets the new gate
only at $r$; its remaining vertices are rootward of
the gate. The pole $w$ is rootward when $r$ follows
$w$, and is an excluded gate end when $r=w$. The
pin $p$ is rootward too. $pw$ is rootward of every
genuine child tooth, and in the advancing case $pr$
is absent since $w$ was the last old upper neighbour
of $p$. A non-pole child gate lies outside this
replacement strip and retains its strict set.
This proves (i) before any singleton assumption.

An interior child vertex is strict in the pocket.
Every possible parent residual neighbour is already
child residual. Outside the pocket only its two
target-gate ends can be residual, and the two
parent pockets have no edge between their strict
sets. Thus it remains interior by the boundary
characterization of Lemma~\ref{lem:strip}; removing
auxiliary edges creates no residual neighbour.
Every child first-spine cell survives on the
parent first spine or maps to its merged spinal
cell. All real non-pole boundary vertices remain
on $U$ in \eqref{eq:liftfrontier}, and non-pole
chords are unchanged. A vertex incident with a
contracted spinal cell therefore becomes interior
or remains incident with the merged spinal cell.
This is a consequence of the frontier and chord
description, not only the abstract tree quotient.
The pole $w$ stays spinal for $r=w$ and becomes
interior otherwise; $p$ stays incident with the
cell at $cp$. This proves (ii).

An initial right-corner path cannot contain both
a branching tooth attachment $Y$ and a later
first-spine cell $W$. It turns down the right
tooth at its first branch, while $W$ is on the
other continuation. If the contraction reaches
$Y$, any surviving terminal sub-tooth still
attaches strictly before $W$. Reached old parent
teeth disappear wholly, and surviving ones lie
rootward of the merged cell. This proves (iii).

A left lift has no corner contraction and no
auxiliary edge. It appends the child first spine
at the cell of $cp$. The real source-ear ends
remain incident with that cell, and all other
child incidences and strict tooth sets persist.
A completed right continuation made into a tooth
attaches before the new child spine. Thus all
three assertions hold for left lifts as well.
\end{proof}

\begin{lemma}\label{app:toothcontacts}
At every elementary prefix of an actual
\textnormal{Sweep} call, the strict set of every
genuine source or residual tooth has exactly
two adjacent neighbours on the opposite side.
For a residual tooth neither neighbour is the
fixed source endpoint $a_1$. At a protected
complete-round state the source assertion also
holds for the continuation beyond a degree-$2$
active mark.
\end{lemma}
\begin{proof}
The strict side of any boundary chord has at least
two opposite contacts. The first and last edges
of its frontier arc have opposite supporters.
If these were equal, that vertex would be a
third common neighbour of the chord ends, in
addition to their two facial apices on their
own side. This gives a nonfacial triangle.
The observation is symmetric in the two sides.

For source teeth strengthen the protected-state
induction by including the continuation beyond
a degree-$2$ active mark. Initially there is
none. By Proposition~\ref{prop:macro}, a new
tooth or continuation comes from a completed
right pocket $R$. Its strict set is contained
in $R$. Absorbed old cells merge at the
rootward cell of $cp$, and the continuation
consists of the completed child path. Its
strict sides exclude $p$ and the old source
ends. Once $p$ and $R$ have moved, its only
possible lower contacts are $a_R,b_R$. Both
are necessary by the preceding observation,
and their edge is the pocket gate. An
inherited protected tooth is unchanged or
absorbed wholly. If unchanged, it cannot
lose one contact while remaining a tooth.
This also treats an old active continuation
made genuine by the next pin.

At an elementary right prefix use induction
in the smaller child. By
Lemma~\ref{app:lifting}(i), a retained tooth
has a subset of its old strict set and
acquires no old parent vertex. Its strict
vertices have no extra parent lower contacts.
Target-gate ends are already child residual,
and no edge meets the strict left pocket.
Its parent contacts are therefore contained
in its two child contacts, and hence equal
them. Their edge is actual, since auxiliary
edges are incident with a fixed child source.
In a left lift the strict sets and contacts
of child teeth are unchanged. The completed
right continuation, if made a tooth, has the
pair already established. This proves the
source assertions at every prefix.

For residual teeth induct on the movable-set
size, retaining the exclusion of $a_1$.
Complete-round residual trees are paths.
After a pin $p$, a new tooth can only be
the pending left pocket $L$ while a right
continuation remains. By Lemma~\ref{lem:caps},
its strict vertices have no old upper contact
except $c$ and no edge to the strict right
pocket. Their contacts throughout that right
call are exactly $c,p$. Both avoid $a_1$.
$p$ is movable and $c$ precedes the distinct
last neighbour $w$ of $p$.

The right child has sources $p,w$. Its
residual tooth contacts avoid $w$ by
induction, and cannot be temporary ears.
They lie in $\{p\}$ together with selected
right-pocket vertices. A strict right-pocket
vertex with an old parent upper neighbour
lies on the old lower-frontier base of the
auxiliary fan, hence is adjacent to $w$
in the child. No tooth vertex has this
property, since its whole contact set
avoids $w$. Thus no extra parent contact
appears. The pair and its actual edge are
unchanged, as every auxiliary edge meets
$w$. The pair also avoids the parent's
$a_1$. Lower lifting contracts no child
cell or strict chord-side.

In a left child the sources are $c,p$,
so its contact pair avoids $p$ and lies
in $\{c\}$ together with selected left
vertices. Every old parent contact is
already $c$, and no edge meets the
completed strict right pocket. The pair
is unchanged and avoids the parent's
$a_1$. Lower lifting simply prefixes
the old path to the child spine.
Lemma~\ref{app:reflected} shows these
are all residual teeth, completing the
induction.
\end{proof}

\begin{corollary}\label{app:singletons}
At an actual root prefix after all
$C_1,\ldots,C_m$ have been output,
every genuine tooth on either side
is one original low vertex. It is
unmarked and not adjacent to $A$ in $G$.
\end{corollary}
\begin{proof}
Let $xy$ be its gate and $l,r$ its
opposite contacts in frontier order.
Lemma~\ref{app:toothcontacts} gives
the quadrilateral $xyrlx$, whose
strict side is exactly the tooth.
Its cross-edges are original, since
every added root spoke has both ends
upper. An upper tooth gate is also
original. Chords incident with $B$
lie on its first corner path, an
initial part of the full first spine,
and cannot be genuine tooth gates.
Every lower edge is original. For
a lower tooth its upper contact
edge has a mixed facial apex in
the tooth, whereas both apices of
every added spoke are upper, with
the source ear as an apex of $BD$.
Thus that edge is original too.

The contact edge $lr$ has an apex
on its own side and another in the
strict tooth, where the strip
changes from supporter $l$ to $r$.
Either diagonal of the quadrilateral
would give a third common neighbour
of $l,r$, a nonfacial triangle.
No original edge away from $A$
was deleted, so the quadrilateral
is induced in $G$ as well.

The vertex $A$ lies on the other
side. Since $\deg_G(A)>4$, it
has an original neighbour outside
the four corners, on that same
side. The exterior is therefore
not a singleton. By
Proposition~\ref{red:structure} the
whole tooth is one original
degree-$4$ vertex. Its four
neighbours are the four cycle
vertices, so it is not adjacent
to $A$; it is unmarked by the
same reduction lemma.
\end{proof}

\section{Reassignment along an incidence forest}\label{app:forestsection}

Fix a root prefix after the fan is complete, with at least one of
the other marks on each side. Delete the singleton genuine teeth
on both sides, leaving induced cores $K_U,K_V$. Their boundary
trees are the full first-spine paths $P_U,P_V$, rooted at the
fixed ears. Each core retains a high mark, so neither is merely
its root-ear triangle; both paths have at least two cells.

\begin{lemma}\label{app:cores}
Each deleted tooth vertex $z$ can be attached as a triangular
ear on an exposed edge of either core. These choices commute,
and every assignment gives two induced near-triangulations
without separating triangles. Their boundary trees are the
fixed core paths with one leaf per assigned vertex.

Let $u(z)\in V(P_U)$ and $v(z)\in V(P_V)$ be the cells of
the two attachment edges. Form the bipartite multigraph $J$
with edge $z$ joining $u(z)$ and $v(z)$. A choice of an owner
for each edge gives two boundary-subcubic disks precisely
when each cell $T$ owns at most
\begin{equation}\label{app:capacity}
 3-\deg_{P_U\cup P_V}(T)
\end{equation}
edges. Root-ear cells are isolated in $J$. In the original
assignment every cell owns at most one edge.
\end{lemma}
\begin{proof}
The four neighbours of a deleted low split into its original
gate pair and its opposite contact pair. All remain in the
cores, since original lows are independent. The gate becomes
exposed when the tooth is deleted. The opposite edge was
already exposed and stays so. Another triangular-ear
deletion could remove it only if that other low were an
endpoint, contradicting independence. These leaf deletions
merge no other cell.

Both attachment triangles are original faces. Distinct
lows are nonadjacent and cannot use the same exposed edge.
Together with its inner facial apex they would give three
common neighbours of its ends. Their stars consequently
attach in any order without crossing or extra induced
edges. This proves the asserted disk and tree descriptions,
and no separating triangle is introduced.

An attachment edge is not a side of a temporary ear, as
the low has no such adjacency. Nor is it its base, which
is not exposed in a nontrivial core. Thus root-ear cells
are isolated. Each assigned ear adds one incidence at
its owner, giving \eqref{app:capacity}. A subcubic comb
has at most one genuine tooth at each spine cell, and
its terminal first-spine leaf owns none.
\end{proof}

Orient each edge of $J$ from its owner in the actual
prefix to its opposite attachment cell. Order the upper
core cells from the source ear along $P_U$.

\begin{lemma}\label{app:forest}
For successive owner arrows
\[
 U\mathbin{\mathop{\longrightarrow}\limits^{z}}V
  \mathbin{\mathop{\longrightarrow}\limits^{y}}U',
 \qquad U,U'\in V(P_U),\quad V\in V(P_V),
\]
the cell $U'$ is strictly later than $U$ on $P_U$.
Consequently $J$ is a forest.
\end{lemma}
\begin{proof}
The lower tooth $y$ was born as a pending left pocket
of a round in an active call. Residual lifting replaces
only target-ear incidences, so its strict set never
changes in ancestors. The birth pocket is therefore
exactly $\{y\}$. Write $p$ for its pin, $c$ for its
first old upper neighbour, and $a_Rb_R$ for its right
gate. Its opposite contact edge remains $cp$ through
all lifts, by the fixed-right-source exclusion in
Lemma~\ref{app:toothcontacts}.

The cut lies during that round's unfinished right
call, allowing the empty prefix immediately after
$p$. Once the right pocket is complete, the lower
tree follows the left arm as a path, and a singleton
left pocket has no intermediate transfer. The lower
owner cell $V$ is the central cell at the two pocket
gates. It stays unchanged. The right call only
grafts its residual suffix at $a_Rb_R$.

The upper tooth $z$ predates $p$. Otherwise it is
a strict right-pocket vertex and its two residual
contacts on $V$ must be $a_R,b_R$. It would then
be the unique inner facial apex of the child's
target edge. Any induced child suffix with a
movable vertex must contain this apex, since
that edge still has an inner triangular face.
Selecting $z$ would complete the right pocket,
a contradiction. Nor is $z=p$. The edge $py$
is original and would join two original lows.
For originality inside nested calls, every
auxiliary pole was already selected when
introduced and stays selected in descendants;
neither the movable pin $p$ nor residual $y$
can be one. A root added edge has two original
$A$-neighbour ends, whereas $y$ is not an
$A$-neighbour by Corollary~\ref{app:singletons}.

A vertex-incidence observation is essential here.
A global singleton tooth vertex is a boundary
vertex not incident with a full first-spine
cell; only its two excluded gate ends meet
the spinal attachment. By
Lemma~\ref{app:lifting}(ii), it cannot arise
from a local interior or spinal vertex, or
from a fixed source endpoint, initially
spinal. Thus if $z$ belongs to the birth
call's movable set, it lies in a surviving
local genuine tooth. Part (i) of that
lemma gives its strict-set genealogy.

Immediately after the birth pin,
Lemma~\ref{lem:absorb} places a fresh leaf
at $cp$, strictly after all old branching
cells. During the right call old teeth
are unchanged or absorbed wholly. Every
surviving old tooth is therefore attached
strictly before the cell at $cp$. Reaching
its attachment would absorb the entire
tooth. This includes an old active
continuation made genuine by the fresh
pin leaf. The preceding observation
applies this conclusion to $z$ in the
birth call.

Strictness persists in ancestors by
Lemma~\ref{app:lifting}(iii). An initial
right corner turns into a tooth at its
first branch and cannot merge a surviving
owner with a later spinal cell; reached
old parent teeth vanish wholly. A left
lift appends the child spine. If $z$ is
outside the birth call, consider the
first ancestor separating it from that
call. It is retained old upper material,
or lies in a completed right continuation
while the active call is left. In the
latter case the birth $cp$ cell maps to
a non-root cell of the left-child spine.
Its contact pair excludes that child's
fixed right source, so $cp$ cannot be
the fixed source base. Either owner
is rootward of the birth $cp$ cell.
It cannot be in an unprocessed left
pocket, since it is upper.

Globally the cell of $cp$ is exactly
$U'$, the opposite attachment cell of
$y$. Deleting singleton leaves identifies
no spinal cells. Hence $U$ is strictly
before $U'$ on $P_U$.

Every vertex of the owner orientation
has outdegree at most one. An undirected
cycle would require every cycle vertex
to contribute one outgoing cycle edge,
and would consequently be directed.
As $J$ is bipartite, its $2$-edge
segments would strictly increase the
upper core index, an impossibility.
This includes a parallel $2$-edge
cycle, so $J$ is a forest.
\end{proof}

\begin{lemma}\label{app:repair}
One prescribed upper core cell can be made to
own no low ear while both boundary trees remain
subcubic. All marks, fan vertices, and fixed
endpoints retain their original sides.
\end{lemma}
\begin{proof}
If the cell owns no edge, nothing is needed.
Otherwise its tree component has a unique
cell of outdegree zero, since it has one
fewer edges than vertices and all outdegrees
are zero or one. Follow owner arrows to
that cell and reverse every ownership on
the path. The first cell loses its ear,
each intermediate cell loses and receives
one, and the last receives one. Every
nonisolated core cell has capacity at
least one in \eqref{app:capacity}.
Lemma~\ref{app:cores} gives the induced
boundary-subcubic disks. The moved vertices
are unmarked original lows not adjacent
to $A$, so none is a fan vertex or a
fixed endpoint.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.95\textwidth]{figures/owner_path.pdf}
\caption{A schematic owner-path reversal. Thin lines are
the fixed core paths and arrows are incidence edges.
Reversal empties $U$; intermediate cells exchange one
ear for another, and the previously empty $V'$ receives one.}
\label{fig:ownerpath}
\end{figure}

\section{A path avoiding the added spokes}\label{app:pathsection}

The next argument uses the $3$-edge Tutte-cycle
theorem to prescribe the first original edge and
the rootward gate. It applies directly in the
filled corner cell, with its added spokes present.

\begin{lemma}\label{app:originalpath}
Let $W\subseteq V(G')\setminus\{A,E,F\}$
contain $B,D,C_1,\ldots,C_m$. Suppose $G'[W]$
with the ear $\alpha$ behind $BD$ is
boundary-subcubic. Let $\phi$ be the far cell
on its $B$-corner path, starting at the
source-ear cell. If $\phi$ contains no added
spoke, or has at most one gate not incident
with $B$, then $G[W]$ has a spanning
$B$--$D$ path.
\end{lemma}
\begin{proof}
Let $Bq$ be the first source-frontier edge
and $Bw$ the rootward gate of $\phi$.
The edge $Bq$ is original. Indeed, the
neighbours of $B$ in $G'-A$, in disk
order, are its original neighbour segment
from $F$ to $C_1$, followed by
$C_2,\ldots,C_m,D$. In the induced
source disk its neighbours other than
$\alpha$ form an interval from $q$ to
$D$. The interval contains $C_1$, so
$q=C_1$ or $q$ is an original nonfan
neighbour before $C_1$. Both give an
original edge $Bq$. The two rim edges
of $\phi$ at $B$ are $Bq,Bw$.

Deleting $B$ from the source graph
leaves a chain of blocks along its
$B$-corner path. Its first end block
consists of the filled cell $R_0$ of
$\phi$, minus $B$, and its branches
at gates not incident with $B$. It
meets the rest only at $w$.
Corollary~\ref{classical:subcubic}, with
the source ear deleted, supplies a
spanning $B$--$D$ path. It must first
traverse this block and leave at $w$.
Entering it later through $w$ would
require a second visit to $w$ to
reach the endpoint $D$.
If $R_0$ contains no added spoke,
the first edge is original; the
whole path is then original because
all added edges meet $B$.

Now suppose there is at most one
off-corner gate, called $e$ when
present. Work in $R_0$ alone, before
including its attached branch. Its
rim is induced. It bounds a face
of the graph induced by the source
boundary vertices, and a chord would
subdivide that face. There is no
separating triangle in the full
source disk. The source ear lies
outside $\phi$, so a triangular
rim with an interior vertex would
be separating in that full disk.
Thus a triangular $R_0$ is just
its boundary triangle, which
suffices. Otherwise
apply Lemma~\ref{classical:tutte-cycle}
with the at most three outer edges
\[
 Bq,\qquad Bw,\qquad e\quad
 \text{(when present)}.
\]
By Lemma~\ref{classical:disk}(iv), this cycle is Hamiltonian in $R_0$.

The cycle uses exactly $Bq,Bw$ at
$B$. Delete $Bw$ to obtain a spanning
$B$--$w$ path whose only edge at
$B$ is the original edge $Bq$.
It contains no added spoke. If $e$
is present, its attached branch
with a new ear behind $e$ is
boundary-subcubic. The new ear
incidence replaces the old incidence
with $\phi$. Its spanning endpoint
path from Corollary~\ref{classical:subcubic}
can replace $e$. The branch contains
no $B$, so all its edges are original.
This substitution is also valid
when $e$ is incident with $w$.

Replace the initial $B$--$w$ part
of the earlier spanning $B$--$D$
path by the constructed path.
The remaining part avoids $B$
and is therefore original too.
\end{proof}

\begin{lemma}\label{app:pairedpaths}
At any actual root prefix after fan
completion with a remaining mark on
each side, there is a partition into
a spanning $B$--$D$ path and a
spanning $F$--$E$ path using only
edges of $G$, with the same marked
allocation as the prefix.
\end{lemma}
\begin{proof}
Let $\phi$ be the far source
$B$-corner cell. If it has no added
spoke, or at most one off-corner
gate, use Lemma~\ref{app:originalpath}.
The target path follows from
Corollary~\ref{classical:subcubic}, since
all target edges are original.

Otherwise $\phi$ has its rootward
$B$-gate and two off-corner gates.
The $B$-corner is an initial part
of the source first spine. Thus
one off-corner gate continues the
spine and the other supports a
genuine tooth. In the fixed core,
$\phi$ is internal and owns that
one low ear. Lemmas~\ref{app:forest}
and \ref{app:repair} empty it,
preserving subcubicness and all
marked and fan allocations. Its
remaining off-corner gate is the
spine gate. Core cells are fixed.
An ear reassigned to the source
and incident with $B$ could use
only its exposed original edge
$Bq$, which belongs to $\phi$;
the other exposed side at $B$
meets the temporary ear. Since
no ear is assigned to $\phi$,
its filled far $B$-corner cell
is unchanged.
Lemma~\ref{app:originalpath} gives
the original source path, and
Corollary~\ref{classical:subcubic} gives
the original target path. Delete
the two temporary ears.
\end{proof}

\section{Proof of Theorem~\ref{thm:ordered}}\label{app:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:ordered}]
Choose a counterexample of minimum
order with its failing quartet.
Proposition~\ref{red:structure} gives
the properties assumed in
Section~\ref{app:fansection}.
Fix a mark $A$. Lemmas~\ref{cell:common},
\ref{cell:contacts}, and
\ref{cell:triple} provide the closed
marked cell and its guard. Construct
the single source fan and the
$2$-ear instance $\mathcal F$.

Theorem~\ref{thm:strong} supplies
one elementary order with all
the induced partitions. By
Lemmas~\ref{app:phase} and
\ref{app:guard}, the whole fan
precedes the other three marks.
Name those marks $x,y,z$ in
output order. Take the cuts
immediately after $x$ and after
$y$. Each side retains a high
mark, so Lemma~\ref{app:pairedpaths}
applies separately to both.
It gives disjoint spanning paths
$P:B\to D$ and $Q:F\to E$
using original edges, with mark
sets $\{x\}$ and $\{y,z\}$ at
the first cut, and $\{x,y\}$
and $\{z\}$ at the second.

The original edges $DE,FB$ join
the paths to a Hamiltonian cycle
of $G-A$. Insert $A$ on either
of these two edges, using its
original adjacencies. With the
first partition, the two insertions
realize the two possibilities in
which the mark opposite $A$ is
$y$ or $z$, regardless of their
order on $Q$. With the second,
they realize the possibilities
in which the opposite mark is
$x$ or $y$. The three cyclic
orders of four marks up to
reversal are determined by the
mark opposite $A$. Hence these
cycles realize all three,
including the prescribed order,
a contradiction.
\end{proof}

\section{A quadratic lower bound}\label{sec:quadratic}

We give a short application of \Cref{thm:main} to counting Hamilton
cycles. Write $h(G)$ for the number of Hamilton cycles of $G$, counted
without orientation. We use two classical results. Mader~\cite{Mader1972}
proved that, in an edge-minimal $k$-connected graph, the vertices of
degree greater than $k$ induce a forest. Sanders~\cite{Sanders1997}
proved that every $4$-connected planar graph has a Hamilton cycle
through any two prescribed distinct edges.

\begin{proof}[Proof of \Cref{cor:quadratic}]
We induct on $n$. Since $n\ge6$, the case $n=6$ follows from Whitney's
theorem. Let $T$ be a $4$-connected plane triangulation on $n\ge7$
vertices.

Suppose first that the degree-$4$ vertices of $T$ are independent,
and let $q$ be their number. Each such vertex is incident with four
faces, and each face contains at most one of them. Hence
$q\le(n-2)/2$.
Choose an edge-minimal $4$-connected spanning subgraph $H$ of $T$, and
put $F=E(T)\setminus E(H)$ and $r=|F|$. Let $L$ be the set of
degree-$4$ vertices of $H$, and put $\ell=|L|$. Every vertex of $L$
that has degree greater than four in $T$ is incident with an edge of
$F$, so $\ell\le q+2r$. By Mader's theorem, $H-L$ is a forest. Thus
\[
 3n-6-r=|E(H)|
 =4\ell-|E(H[L])|+|E(H-L)|
 \le n+3\ell\le n+3q+6r,
\]
and consequently
\[
 7r\ge2n-6-3q\ge\frac{n-6}{2}.
\]

For each $S\subseteq F$ with $|S|\le2$, Sanders' theorem gives a
Hamilton cycle $C_S$ of $H+S$ containing $S$. When $|S|<2$, supplement
$S$ with edges of $H$ before applying the theorem. Since
$E(C_S)\cap F=S$, different sets $S$ give different cycles. Therefore
\[
 h(T)\ge1+r+\binom r2
 \ge1+\frac{(n-6)(n+8)}{392}
 >\frac{n^2}{392}.
\]

It remains to consider adjacent degree-$4$ vertices $x,y$.
Their common neighbours $b,d$ are the third vertices of the two
faces incident with $xy$. These are their only common neighbours,
since every triangle of $T$ is facial. There are distinct vertices
$a,c$ such that
\[
 N_T(x)=\{a,b,d,y\},\qquad N_T(y)=\{b,c,d,x\}.
\]
The six faces incident with $x$ or $y$ form a disk bounded by
$abcd a$; see \Cref{fig:degree-four-contraction}. Its complementary disk is $D=T-\{x,y\}$, which is $2$-connected
since $T$ is $4$-connected. The edge $bd$ is
absent, since the neighbours of a degree-$4$ vertex induce a cycle.
If $ac$ were present, the triangles $abc$ and $acd$ would both be
facial, forcing $n=6$. Thus $D$ is a near-triangulation without
separating triangles, with chordless outer cycle $abcd a$ and $n-6$
interior vertices.

\begin{figure}[!htb]
\centering
\includegraphics[width=.82\textwidth]{figures/degree_four_contraction.pdf}
\caption{The local replacement at adjacent degree-$4$ vertices $x,y$.
The edge $xy$ is drawn thick. The complementary disk $D$, attached
along $abcd a$, is the same on both sides and is not drawn.}
\label{fig:degree-four-contraction}
\end{figure}

Let $T'$ be obtained by contracting $xy$ and suppressing duplicate
edges. This replaces the $2$-vertex disk by a cone over $abcd a$.
Because the quadrangle has no chord, every new triangle is facial;
all other triangles are inherited from $T$. Hence $T'$ is a
$4$-connected triangulation on $n-1$ vertices. Every Hamilton cycle
of $T'$ lifts to a Hamilton cycle of $T$ containing $xy$. Replace its
passage through the contracted vertex by a passage through $x,y$.
This is possible for every pair of distinct neighbours, since $a$
is adjacent to $x$, $c$ to $y$, and $b,d$ to both. Choose one lift
for each cycle. The chosen lifts are distinct, as contraction
recovers the original cycle.

By \Cref{thm:main}, the disk $D$ has at least $n-5$ spanning pairs of
disjoint paths $P_i:a\to b$ and $R_i:c\to d$. Indeed, the possible
sizes of $V(P_i)\setminus\{a,b\}$ range from $0$ to $n-6$.
Each pair gives the Hamilton cycle
\[
 aP_i b\,y\,cR_i d\,x\,a
\]
of $T$. These cycles avoid $xy$, and deleting $x,y$ recovers the
corresponding path pair. They are therefore distinct from one
another and from all the lifted cycles. Applying the induction
hypothesis to $T'$ gives
\[
 h(T)\ge h(T')+n-5
 \ge\frac{(n-1)^2}{392}+n-5
 \ge\frac{n^2}{392},
\]
where the last inequality holds for $n\ge7$.
\end{proof}

Only the linear number of path pairs supplied by \Cref{thm:main} is
needed here. The quadratic bound is a separate consequence of the
nested theorem and the two classical results above; its proof uses
neither \Cref{thm:ordered} nor the counting theorem of
Liu, Wang, and Yu~\cite{LiuWangYu2026}. We make no attempt to optimize
the constant.

\section*{Use of artificial intelligence}

\Cref{thm:main} was proved by the human authors. We subsequently provided this proof to OpenAI's ChatGPT, which succeeded in generating a proof of \Cref{thm:ordered}. ChatGPT was also used to assist with drafting and revising the manuscript.

\bibliographystyle{abbrv}
\bibliography{paper}
\end{document}